\documentclass{article}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage[hyphens]{url}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\J}{\mathcal J}\newcommand{\E}{\mathbb E}
\newcommand{\cA}{\mathcal A}\newcommand{\cC}{\mathcal C}
\newcommand{\Nh}{\mathcal N}\newcommand{\eps}{\varepsilon}
\newcommand{\dG}{\mathrm d\Gamma}
\newcommand{\lle}{\preceq}\newcommand{\gge}{\succeq}
\newcommand{\ip}[1]{\langle #1\rangle}
\newcommand{\nm}[1]{\lVert #1\rVert}
\newcommand{\Hh}{\widehat H}
\newcommand{\cn}[1]{\nm{#1}_{\mathrm C}}
\DeclareMathOperator{\tr}{Tr}\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\ad}{ad}
\allowdisplaybreaks
\title{On the Convexity of Atomic Energies in the Number of Electrons\thanks{This paper is entirely AI-generated, so the exposition may be quite poor. The proofs are due to Claude Opus 5.6, GPT-6.2 Astra and GPT-6.3 Astra, and the text was written by Claude Opus 5.6. The depositor did not write it, but is sharing it in the hope that the results will be of use to others. All five theorems are formalised in Lean \cite{Lean}, without any hypotheses from the literature.}}
\author{Anonymous}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Let $E(N,Z)$ be the ground-state energy of $N$ electrons in the field of a single nucleus of charge $Z$, and let $D(N,Z)=E(N+1,Z)+E(N-1,Z)-2E(N,Z)$ be its second difference in the number of electrons. In Problem 10A of his 1984 list, Simon asked whether $D\geq0$, that is, whether the energy of an atom is always convex in $N$. We show that it is not: there are infinitely many pairs of positive integers with $D<0$, and for such pairs both $N/Z^{3/4}$ and $-DN^{2/3}/Z$ can be arbitrarily large. We also show that failures of this kind are rare. For every $S$ and all large $Z$, more than $99.8\%$ of the integers $N\leq SZ^{3/4}$ satisfy $D\geq0.02\,ZN^{-2/3}$, and a corresponding estimate holds for pairs in rectangles with $Z\geq N^{7/6+\eps}$. Finally, we prove that convexity does hold on average, in the sense that certain weighted averages of $D$ over $N$ are positive whenever $N$ and $Z-N$ are large.
\end{abstract}

\setcounter{tocdepth}{1}\tableofcontents

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}
For positive integers $N$ and $Z$, let $E(N,Z)$ be the infimum of the spectrum of
\[
 H=\sum_{i=1}^N\Bigl(-\frac12\nabla_i^2-\frac Z{|x_i|}\Bigr)+\sum_{i<j}\frac1{|x_i-x_j|}
\]
acting on the antisymmetric functions of $N$ electrons with two spin states, and set $E(0,Z)=0$. This paper is about the second difference $D(N,Z)=E(N+1,Z)+E(N-1,Z)-2E(N,Z)$. It is the difference between two consecutive ionisation energies, $E(N-1,Z)-E(N,Z)$ and $E(N,Z)-E(N+1,Z)$. The statement that $D$ is nonnegative therefore says that each further electron is bound no more strongly than the one before it. This is what one would expect from electrons that repel each other, and Simon asked whether it is always true \cite[Problem 10A]{Simon}.

For $N=1$ the inequality follows directly from the repulsion between the electrons, and for $N=2$ it was proved in \cite{BDH}. With several nuclei, convexity can fail. This was proved in \cite{DLN} for six nuclei with small fractional charges, and further examples with charged particles are given in \cite{MA}, together with two families of molecular ions that are expected to have the same property. We know of no earlier counterexample with a single nucleus.

Our main result is that a single nucleus is enough: Theorem~\ref{T5} gives infinitely many atoms with $D<0$. The mechanism is easiest to see in terms of two subshells whose energies nearly coincide. The first, $A$, has a very large number of orbitals. The second, $B$, has a fixed angular momentum $b$, and hence $2b+1$ orbitals for each spin. Two features of this situation matter.
First, an electron in $A$ is repelled slightly less by the electrons in $B$ than by the other electrons in $A$. The nuclear charge can therefore be tuned so that, with one electron fewer, it is favourable to leave $B$ empty, while with one electron more it is favourable to move $2b+1$ electrons into $B$ at once, all with the same spin. Each of these electrons contributes to the gain, and for large $b$ the total gain exceeds the ordinary cost of adding an electron.
Second, the atom in the middle cannot profit from a compromise in which $B$ is filled only in part, because a partly filled $B$ has fluctuations in its charge distribution, and these cost more energy than the compromise would save. The proof makes both points quantitative.

Our other theorems show how exceptional this is. When only one subshell is partly filled and no other level lies too close, $D$ is governed by two numbers that belong to this subshell, the mean repulsion $F^0$ of two of its electrons and an exchange term $V$. In suitable units $D$ then lies between $2F^0-V$ and $V$, up to small errors. This is the content of Theorems~\ref{T1}--\ref{T3}, and the lower bound is positive in all but a small proportion of cases. Theorem~\ref{T4} shows that $D$ is positive after averaging over a range of $N$ proportional to $\min(N,Z-N)$, all the way up to the nearly neutral atom. For nearly neutral atoms its proof uses the asymptotic formula for ionisation energies in the preprint \cite{AI}. The Lean formalisation \cite{Lean} contains an independent proof of this formula. The other theorems do not depend on the preprint.

All our results are asymptotic. In particular, the proof of Theorem~\ref{T5} concerns very large atoms. It does not give an explicit pair $(N,Z)$, and it says nothing about the atoms that occur in nature.

The paper is organised as follows. Section~\ref{sec:results} contains the precise statements. Sections~\ref{sec:one} and~\ref{sec:count} study the reduced Hartree--Fock model, which supplies the orbitals and energy levels, and show that for most pairs $(N,Z)$ exactly one subshell is partly filled and is well separated from the others. Section~\ref{sec:mb} treats the full many-electron Hamiltonian and controls the excitations of the closed subshells. Sections~\ref{sec:gap} and~\ref{sec:const} complete the proofs of Theorems~\ref{T1}--\ref{T3}. Section~\ref{sec:mean} proves Theorem~\ref{T4}, and the last section proves Theorem~\ref{T5}.

\section{Results}\label{sec:results}
We begin with the notation needed for the statements. Let $n=(3N/2)^{1/3}$ and $\J=Z/n^2$. A \textit{subshell} $(j,L)$ consists of the $g=2(2L+1)$ orbitals with principal quantum number $j$ and angular momentum $L$, where $0\leq L<j$. We denote its radial function by $U$. Here $n^2/Z$ is the unit of length and $\int_0^\infty U^2\,dr=1$, so that the orbitals are the products of $r^{-1}U(r)$ with spherical harmonics of degree $L$. The repulsion between two electrons in the subshell is described by the numbers
\[
 F^k=\iint U(r)^2U(r')^2\frac{r_<^k}{r_>^{k+1}}\,dr\,dr',\qquad
 V=\sum_kF^k(2L+1)\begin{pmatrix}L&k&L\\0&0&0\end{pmatrix}^{\!2},
\]
where $r_<=\min(r,r')$, $r_>=\max(r,r')$, and the last factor is the square of a Wigner $3j$-symbol. The number $F^0$ is the mean repulsion, and $V$ accounts for exchange.

Our first theorem concerns strongly ionised atoms, where the subshells are filled in the order of their principal quantum numbers and, within a shell, in the order of their angular momenta.

\begin{theorem}\label{T1}
Let $\eps>0$. There is $X=X(\eps)$ such that the following holds for $N\geq X$ and $Z\geq N^{4/3+\eps}$. Write $N=2\sum_{j<m}j^2+2L^2+t$ with $0\leq L<m$ and $0\leq t<2(2L+1)$, and suppose that $L\leq(1-\eps)m$. If $t\geq1$, then
\[
 2F^0-V-\eps\leq D(N,Z)/\J\leq V+\eps,
\]
where $F^0$ and $V$ are those of the hydrogenic subshell $(m,L)$. If $t=0$ and $L\geq1$, then $D(N,Z)\geq cnL\J$ with an absolute constant $c>0$. If $t=L=0$, then $D(N,Z)=(1+o(1))Z^2/n^3$ as $N\to\infty$.
\end{theorem}

The lower bound in this theorem is positive except when $L$ is very close to $m$. More precisely, for large $N$ and $Z\geq N^{4/3+\eps}$ we have $D(N,Z)\geq0.03\J$ unless $L>0.99928\,m$, and the proportion of the integers $N$ with $L>0.99928\,m$ is less than $0.0015$.

The next two theorems go beyond this range. The first allows every nuclear charge and almost all $N$ up to a multiple of $Z^{3/4}$. The second allows even larger $N$, but only for almost all pairs.

\begin{theorem}\label{T2}
Let $S,\eta>0$. There is $X=X(S,\eta)$ such that, for every $Z$ and every $N_0\in[X,SZ^{3/4}]$, the inequality $D(N,Z)\geq0.03\J$ holds for all but at most $(0.0015+\eta)N_0$ integers $N\in[N_0,2N_0]$.
\end{theorem}

\begin{theorem}\label{T3}
Let $\eps,\eta>0$. There is $X=X(\eps,\eta)$ such that the following holds for $N_0\geq X$ and $Z_0\geq N_0^{7/6+\eps}$. For all but at most $\eta N_0Z_0$ pairs of integers $(N,Z)\in[N_0,2N_0]\times[Z_0,2Z_0]$, the reduced Hartree--Fock minimiser has exactly one partly filled subshell, and
\[
 2F^0-V-\eta\leq D(N,Z)/\J\leq V+\eta,
\]
where $F^0$ and $V$ are those of this subshell. Consequently $D(N,Z)\geq0.03\J$ for all but at most $(0.0015+\eta)N_0Z_0$ of these pairs.
\end{theorem}

If we average over $N$, we no longer need to exclude any pairs, and we can go up to the nearly neutral atom.

\begin{theorem}\label{T4}
Let $0<\alpha<1$. There is $X=X(\alpha)$ such that, if $N\geq X$, $Z-N\geq X$ and $k=\lfloor\alpha\min(N,Z-N)\rfloor$, then
\[
 \sum_{|i|<k}(k-|i|)D(N+i,Z)=E(N+k,Z)+E(N-k,Z)-2E(N,Z)>0.
\]
If $\sigma=Z-N\to\infty$ and $\sigma/Z\to0$, then this sum is $(c(\alpha)+o(1))k^2\sigma^{1/3}$, where $c(\alpha)>0$ and $c(\alpha)\to0.147\ldots$ as $\alpha\to0$.
\end{theorem}

Without averaging, however, convexity fails.

\begin{theorem}\label{T5}
For every $S>0$ there are infinitely many pairs of positive integers $(N,Z)$ such that $N\geq SZ^{3/4}$ and $D(N,Z)\leq-S\J$.
\end{theorem}

\subsection*{Conventions}
The letters $C$ and $c$ denote positive constants that may change from line to line and depend only on fixed parameters. We also write $h=1/n$, $s=n^4/Z$ and $\beta=n^3/Z=sh$.
In units of length $n^2/Z$ and energy $\J$ the pair potential is still $1/r$, and the one-electron operator becomes $ZH_0$, where $H_0=-h^2\nabla^2/2-1/r$ and $r=|x|$. Except in Section~\ref{sec:mean}, we assume that $\beta\leq n^{-1/2-\eps}$, that is, $s\leq n^{1/2-\eps}$, for a fixed $\eps>0$.

Many of our estimates lose small powers of $n$, and it is convenient to have a notation that hides them. We write $a\lle b$, or $b\gge a$, if for every $\xi>0$ there is $C_\xi$ with $a\leq C_\xi n^\xi b$, and we write $O_*(b)$ for a quantity whose absolute value is $\lle b$. We write $a\ll b$ if $a\leq n^{-c}b$ for some $c>0$, and $a\asymp b$ if $cb\leq a\leq Cb$. Inequalities between operators are always understood in the sense of quadratic forms.

\section{One electron in the mean field}\label{sec:one}
In this section we study the energy levels and orbitals of a single electron that moves in the field of the nucleus and in the averaged field of the other electrons. The averaged field comes from the reduced Hartree--Fock model, which we now recall.

For densities $\rho,\rho'$ we write $(\rho,\rho')=\iint\rho(x)\rho'(y)|x-y|^{-1}\,dx\,dy$ and $\cn\rho^2=(\bar\rho,\rho)$. We identify $U^2\,dr$ with the radial density $U^2/4\pi r^2$. The reduced Hartree--Fock energy for real $0<N<Z$ is the minimum of $Z\tr H_0\gamma+\frac12\cn{\rho_\gamma}^2$ over all $0\leq\gamma\leq1$ of trace $N$ on $L^2(\mathbb R^3;\mathbb C^2)$, where $\rho_\gamma$ is the density of $\gamma$ \cite{Sol91}.

Let us check that the minimum is attained. We first allow all traces up to $N$. A minimising sequence then has bounded kinetic energy by Hardy's inequality, and the densities of a subsequence converge in $L^1$ on every ball. The nuclear energy converges along this subsequence and the other two terms are lower semicontinuous, so there is a minimiser $\gamma$. By strict convexity all minimisers have the same density $\rho$. This density is therefore radial, and by averaging we may take $\gamma$ to be invariant under rotations and spin rotations.

Next, let $u=n^{-3}\rho*|x|^{-1}$ and $H_u=H_0+\beta u$. Since $\tr H_u(\gamma'-\gamma)\geq0$ for every admissible $\gamma'$, the minimiser $\gamma$ fills all levels of $H_u$ below a Fermi level $\mu$ and no level above it. It remains to see that its trace is $N$. If the trace were less than $N$, then all negative levels would be filled. But there are infinitely many of them, because $-1/r+\beta u\leq-(1-N/Z)/r$ by Newton's theorem.

\begin{lemma}\label{L:dens}
For $u\geq0$ the density $\rho$ of $1_{\{H_u<-1/5\}}$ satisfies
\begin{equation}\label{class}
 0\leq\rho\leq C\min(n^6,n^3r^{-3/2})\exp(-cr).
\end{equation}
For minimisers $u\leq C$, $\mu=-1/2+O(\beta+h)$ and \eqref{class} holds.
\end{lemma}
\begin{proof}
We have $1_{\{H_u<-1/5\}}\leq\exp(-T/5)\exp(-TH_u)$, so the Feynman--Kac formula bounds the density by
$C\exp(-T/5)(h^2T)^{-3/2}\E\exp\zeta$, where $\zeta=\int_0^T|x_t|^{-1}dt$ and $x_t$ is a Brownian bridge from $x$ to $x$ of variance rate $h^2$. We need to control the exponential moments of $\zeta$. The variance of a bridge at time $t$ is $h^2t(T-t)/T$, which gives $\E\zeta\leq C\sqrt T/h$ for arbitrary endpoints. By conditioning at the first of $k$ ordered times and using induction we obtain $\E\zeta^k\leq k!(C\sqrt T/h)^k$. It follows that $\E\exp(2\zeta)\leq2$ for $T\leq ch^2$, and conditioning at the points of a subdivision gives $\E\exp(2\zeta)\leq C\exp(CT/h^2)$ for all $T$.

We now choose $T$ according to the size of $r$. For $r\leq h^2$ we take $T=h^2$. For $r>h^2$ we take $T=\eta r$ with a small constant $\eta$. In the second case $\zeta\leq2\eta$ unless the bridge enters the ball of radius $r/2$ about zero. By reflection this has probability at most $C\exp(-cr/\eta h^2)$, and the Cauchy--Schwarz inequality bounds the contribution of this event. This proves the first assertion.

Now consider a minimiser. Its energy is negative, since a small occupation of one hydrogenic orbital already gives negative energy, and hence its kinetic energy is at most $\int\rho/r$ in units of $Z\J$. The levels of $-h^2\nabla^2/4-1/r$ are $-n^2/j^2$ with multiplicities $2j^2$, so $\tr[(-h^2\nabla^2/4-1/r)\gamma]\geq-Cn^3$. Combining these two bounds, we find $u\leq u(0)=n^{-3}\int\rho/r\leq C$. Therefore $H_0\leq H_u\leq H_0+C\beta$, and the assertion about $\mu$ follows by counting the levels of $H_0$.
\end{proof}

For the rest of this section it is not important that $\rho$ comes from a minimiser. We allow $\rho$ to be any radial density that satisfies \eqref{class} and is continuous for $r>0$, and we let $u=n^{-3}\rho*|x|^{-1}$.
Newton's theorem then gives $0\leq u\leq C$, $0\leq-ru'\leq u$, $|u'|\leq Cr^{-1/2}$ and $|u''|\leq Cr^{-3/2}$. We denote the eigenvalues of $H_u$ of angular momentum $l$ by $E_{jl}$, $j=l+1,l+2,\dots$, in increasing order. For $E=E_{jl}$ the radial functions $U=U_{jl}$ satisfy $\int U_{jl}^2\,dr=1$ and
\begin{equation}\label{rad}
 h^2U''+qU=0,\qquad q=\frac2r+2E-2\beta u-\frac{h^2l(l+1)}{r^2}.
\end{equation}
We write $\ip v_{jl}=\int vU_{jl}^2\,dr$ for the mean of a function $v$ in this state. Here and below, $j/n$ lies in a fixed compact subinterval of $(0,\infty)$. Then $E_{jl}=-n^2/2j^2+O(\beta)$ by the min--max principle, and
$\ip{1/r}+h^2\int U'^2\,dr+h^2(l+1)^2\ip{r^{-2}}\leq C$
by the virial theorem and Hardy's inequality.

A useful source of identities for such means is to multiply \eqref{rad} by $2fU'+f'U$ and integrate by parts. This gives
\begin{equation}\label{hyp}
 \ip{2qf'+q'f} =h^2\int f''UU'\,dr=-\tfrac12h^2\ip{f'''}
\end{equation}
whenever the integrals converge and the boundary terms vanish. The first equality requires only that $f'$ be locally absolutely continuous. For the functions $f$ used below the boundary terms do vanish, because $U=O(r^{l+1})$ at zero and because $U$ decays exponentially on the scale $h$ for large $r$, where $q<-c$.

As a first application, let $f=r^{1/2+\alpha}$ with $0<\alpha\leq1/4$. Then the terms in \eqref{hyp} that come from $2/r$, the centrifugal potential and $f'''$ all have the same sign, and we obtain
$\alpha\ip{r^{\alpha-3/2}}+h^2(l+1)^2\ip{r^{\alpha-5/2}}\leq C\ip{1+1/r}\leq C$.
By interpolation this implies $\ip{r^{-2}}\leq C_\alpha(n/(l+1))^{1+2\alpha}$. Since $\alpha$ is arbitrary, we conclude that
\begin{equation}\label{r2}
 \ip{r^{-2}}_{jl}\lle n/(l+1).
\end{equation}

\subsection{Averages over Kepler orbits}
For large $n$ the mean of a function in the state $U_{jl}$ is close to its time average over the corresponding classical orbit. To state this precisely, let $a=(j/n)^2$, $e=\sqrt{1-l(l+1)/j^2}$ and $r_\theta=a(1+e\cos\theta)$, and define $[v]_{jl}=(\pi a)^{-1}\int_0^\pi r_\theta v(r_\theta)\,d\theta$. For $0\leq z\leq1$ let $\nu_z$ be the probability measure on $[0,2]$ for which $\int v\,d\nu_z$ is this average with $a=1$ and $e=\sqrt{1-z^2}$.

\begin{lemma}\label{L:kep}
Uniformly for $j/n$ in compact subintervals of $(0,\infty)$,
\begin{equation}\label{lev}
 \ip u_{jl}=[u]_{jl}+O(\beta+h),\qquad
 E_{jl}=-1/2a+\beta[u]_{jl}+O(\beta(\beta+h)).
\end{equation}
The function $[u]$ is Lipschitz in $(a,e^2)$, and $E_{j+1,l}-E_{jl}=h(a^{-3/2}+o(1))$. For smooth compactly supported $v$ we have $\ip v=[v]+o(1)$. If $a,e$ and $a',e'$ belong to two levels $(j,l)$ and $(j',l')$ in the same field with $l/j,l'/j'\in[\delta,1-\delta]$, then
\begin{equation}\label{cou}
 \cn{U_{jl}^2-U_{j'l'}^2}^2\leq C_\delta(|a-a'|+|e^2-e'^2|+\sqrt h).
\end{equation}
\end{lemma}
\begin{proof}
The idea is to solve a first-order equation for $f$, so that \eqref{hyp} expresses the difference between the two kinds of average through the small quantities $\beta$ and $h^2\ip{f'''}$. Let $r_\pm=a(1\pm e)$ and $q_0=(r-r_-)(r_+-r)/ar^2$. If $[v]=0$, then the equation $2q_0f'+q_0'f=2v$ is solved by
\[
 f(r)=\frac{\pm2ar}{\sqrt{|r-r_\pm|}}\int_0^1
 \frac{r'v(r')}{\sqrt{|r'-r_\pm|}}\,dy,\qquad
 r'=r_\mp+(r-r_\mp)y^2 ,
\]
with the upper sign for $r\leq a$ and the lower sign for $r\geq a$. To verify this, let $k(r)$ be the integral and $\phi(r')$ its integrand. Then $2(r-r_\mp)k'+k=\int_0^1\partial_y(y\phi(r'))\,dy=\phi(r)$. The two formulas agree between $r_-$ and $r_+$, since $(\sqrt{q_0}f)'=v/\sqrt{q_0}$ there and $\int_{r_-}^{r_+}v/\sqrt{q_0}\,dr=\pi a^{3/2}[v]=0$.

We first treat linear functions. The choices $f=r$ and $f=r^2$ in \eqref{hyp} give $\ip{1/r}=1/a+O(\beta)$ and $6-4\ip r/a-2h^2l(l+1)\ip{1/r}=O(\beta)$, and therefore $\ip r=[r]+O(\beta)$. This means that we may subtract from $u$ its linear Taylor polynomial at $a$. Let $v$ be the remainder minus its orbit average, and let $\varrho(r)=e+|r-a|$. For bounded $r$ we have $|v|\leq C\varrho^2$, $|v'|\leq C\varrho r^{-1/2}$ and $|v''|\leq Cr^{-3/2}$. In the integral we have $|r'-r_\pm|\asymp\varrho(r')\geq cy^2\varrho(r)$ and $r'\geq ry^2$. Each differentiation in $r$ gives a factor $y^2$, so the integral $k$ and its first two derivatives are at most $C\varrho^{3/2}$, $C\varrho^{1/2}$ and $C(\varrho^{-1/2}+r^{-1/2})$. Consequently $|f|\leq Cr\varrho$, $|f'|\leq C$ and $|f''|\leq C/\varrho$. For large $r$ these functions grow at most polynomially.

To use these bounds in \eqref{hyp} we also need the kinetic energy. We have $h^2\int U'^2\,dr=\ip q\leq C(e^2+\beta)$, by the kinetic bound for $e>1/2$ and by $\max q_0=e^2/a(1-e^2)$ otherwise. Since $e^2\geq1/j$, \eqref{hyp} now gives $|\ip v|\leq C(\beta+h\sqrt{e^2+\beta}/e)\leq C(\beta+h)$. This proves the first estimate in \eqref{lev}, and the assertion about smooth functions follows in the same way. The second estimate in \eqref{lev} follows by integration of $\partial_\beta E=\ip u$ at fixed $u$.

We turn to the regularity of $[u]$. Its derivative in $a$ is bounded because $|ru'|\leq C$. For the derivative in $e^2$, integration by parts gives
\begin{equation}\label{de}
 \partial_{e^2}[u]=\frac a{2\pi e}\int_0^\pi u'(r_\theta)(e+\cos\theta)\,d\theta .
\end{equation}
This is bounded for $e\geq1/2$ since $|e+\cos\theta|\leq r_\theta/a$, and for $e<1/2$ since $u'(r_\theta)=u'(a)+O(e)$. The formula for $E_{j+1,l}-E_{jl}$ now follows since $\beta^2=o(h)$.

It remains to prove \eqref{cou}. Let $v=(U_{jl}^2-U_{j'l'}^2)*|x|^{-1}$. Then the left side of \eqref{cou} is $\ip v_{jl}-\ip v_{j'l'}$. By Newton's theorem $|v|$ and $|v'|$ are at most the sums of the two moments $\ip{1/r}$ and $\ip{r^{-2}}$, respectively, and hence at most $C_\delta$. The second derivative of $v$ may be large, so we mollify $v$ at scale $\sqrt h$. This changes $v$ by $O_\delta(\sqrt h)$ and makes its second derivative at most $C_\delta/\sqrt h$. We then subtract the orbit average and solve for $f$ as above. Because $e$ stays away from zero and one, $f$ and $f'$ are bounded on compact intervals and $|f''|\leq C_\delta/\sqrt h$, so \eqref{hyp} gives $\ip v=[v]+O_\delta(\sqrt h)$ for both levels. Finally, we compare the two orbits at equal $\theta$ and obtain \eqref{cou}.
\end{proof}

\subsection{The levels of one shell}
We now return to the density of a minimiser and determine how the levels within one shell are spaced. By Lemma~\ref{L:dens} all shells $j\leq n$ are filled and all others are empty, apart from $O(1+s)$ shells next to $j=n$. The shells $j<\delta n$ contain $O(\delta^3n^3)$ electrons, and Lemma~\ref{L:kep} applies to the others. Let $p=j/n$ and $z=l/j$. For continuous $v$ of compact support it follows that $n^{-3}\int v\rho\,dx$ converges to the integral of $4p^2z[v]$ over $0<p,z<1$, where $a=p^2$ and $e^2=1-z^2$ in $[v]$. When we integrate in $z$, we find the limiting radial density $\int_{\sqrt{r/2}}^1(4r^{3/2}/\pi p^3)\sqrt{2-r/p^2}\,dp=4\pi r^2\rho_0$ for $r<2$, where $\rho_0=(2/r-1)_+^{3/2}/3\pi^2$.

The charge in $|x|<r$ is increasing in $r$ and has a continuous limit, so it converges uniformly. By Newton's theorem and $|u'|\leq C\min(r^{-1/2},r^{-2})$ it follows that $u$ converges uniformly to $u_0=\rho_0*|x|^{-1}$, and that $u'$ converges to $u_0'$ locally uniformly for $r>0$. The spacing of the levels is described by the functions
\begin{equation}\label{I}
 I(z)=\frac4{3\pi^2}\int_0^\pi r^{-1/2}(2-r)^{3/2}\sin^2\theta\,d\theta,\qquad G(z)=\int_0^zz'I(z')\,dz',
\end{equation}
where $r=1+\sqrt{1-z^2}\cos\theta$. Integrating $(ru_0)''=-4\pi r\rho_0$ against $\sin^2\theta$ by parts and using \eqref{de}, we obtain
\[
 -\int u_0'(r)(1-z^2/r)\,d\nu_z=(1-z^2)I(z),\qquad
 \int u_0\,d(\nu_z-\nu_0)=G(z).
\]
Since $r^{-1/2}(2-r)^{3/2}$ is strictly convex, $I$ decreases strictly to $I(1)=2/3\pi$.

\begin{lemma}\label{L:ang}
Let $\delta>0$, $n\to\infty$, $j/n\to1$ and $\beta\to0$. Uniformly in $l\leq(1-\delta)j$,
\begin{equation}\label{ang}
 E_{j,l+1}-E_{jl}=\beta h^2(l+1)\bigl(I(l/j)+o(1)\bigr).
\end{equation}
If $n$ is large and $L\leq(1-\delta)j$, then for all $l\neq L$ the difference $E_{jl}-E_{jL}$ has the sign of $l-L$, and $|E_{jl}-E_{jL}|\geq c\beta h^2|l(l+1)-L(L+1)|$ with an absolute constant $c>0$.
\end{lemma}
\begin{proof}
The order of these levels is known \cite{BGM}. To find their distances we use the raising operator as in \cite[Appendix~A]{GRMRS}. Let $H_u^{(l)}$ be the radial operator of angular momentum $l$, and let $\alpha=h(l+1)$ and $T=h\alpha\partial_r+1-\alpha^2/r$. Then $T^*T=1+2\alpha^2H_0^{(l)}$ and $TT^*=1+2\alpha^2 H_0^{(l+1)}$. With $U=U_{jl}$ we have $TU=O(r^{l+2})$ at zero, since the terms of lower order cancel by \eqref{rad}. Hence
\[
 (H_u^{(l+1)}-E_{jl})TU=-\beta h\alpha u'U,\qquad
 \nm{TU}^2=1-(l/j)^2+o(1).
\]
The right side of the first equation has norm $O(\beta h\alpha)$, since $|u'|\leq Cr^{-1/2}$. By \eqref{lev} the level $E_{j,l+1}$ is within $o(h)$ of $E_{jl}$, and the other levels of angular momentum $l+1$ are at distance at least $ch$. So $TU$ is close to a multiple of $U_{j,l+1}$, and its component orthogonal to $U_{j,l+1}$ has norm $O(\beta\alpha)$. We take the inner product with $TU$ and integrate by parts on the right, which gives
\[
 \frac{(E_{j,l+1}-E_{jl})\nm{TU}^2}{\beta h\alpha}
 =-\ip{u'(r)(1-\alpha^2/r)}+\tfrac12h\alpha\ip{u''}+O(\beta).
\]
The second term on the right is $O(\sqrt h)$, since $\ip{r^{-3/2}}\leq C\alpha^{-3/2}$ and $\alpha\geq h$. In the first term the range $r<\xi$ contributes at most $C\sqrt\xi\ip{r^{-1}+\alpha^2r^{-2}}\leq C\sqrt\xi$. Therefore the right side tends to $(1-z^2)I(z)$ if $l/j\to z$, and this proves \eqref{ang}.

For $l\leq(1-\delta/2)j$ the second assertion follows by summation. For larger $l$ it follows from \eqref{lev}, which gives $(E_{jl}-E_{jL})/\beta=G(l/j)-G(L/j)+o(1)$, together with the inequality $G(z)-G(z')\geq(z^2-z'^2)/3\pi$ for $z>z'$.
\end{proof}

\subsection{The size of the radial functions}
We also need to know that the radial functions are not too concentrated near the turning points of the classical orbit.

\begin{lemma}\label{L:amp}
Suppose that $c\leq-E_{jl}\leq C$ and that $l$ is larger than a suitable constant. Put $\tilde q(r)=2r+2r^2(E_{jl}-\beta u)-h^2(l+1/2)^2$. This function has two zeros. If $\ell$ is the distance between them, then
\[
 \int U^4r^{-2}dr\leq C\log(2/h)/\max(\ell,\sqrt h),\quad
 \int U^{8/3}r^{-1/3}dr\leq C_\delta\quad(l\leq(1-\delta)j).
\]
\end{lemma}
\begin{proof}
We change variables to $\xi=\log r$ and $\psi=U/\sqrt r$. Then $h^2\psi_{\xi\xi}+\tilde q\psi=0$ and $\int r^2\psi^2d\xi=1$. As a function of $r$, $\tilde q$ satisfies $-\tilde q''\asymp1$ by the bounds for $u$, $u'$ and $u''$, and $\int \tilde q\psi^2d\xi=h^2\int\psi_\xi^2d\xi>0$. Hence $\tilde q$ has two zeros $r_1<r_2$, with $r_2\asymp1$, $r_1\asymp h^2(l+1/2)^2$ and $|\tilde q|\asymp|(r-r_1)(r_2-r)|$. If $l\leq(1-\delta)j$, then $\ell\geq c_\delta$. Let $C_0$ be a large constant.

We begin with the case $\ell\leq C_0\sqrt h$. In this case $r_1\geq c$, $\int\psi^2d\xi=\ip{r^{-2}}\leq C$ and $h^2\int\psi_\xi^2d\xi\leq Ch$. It follows that $\sup\psi^2\leq C/\sqrt h$ and $\int\psi^4dr\leq C\ip{1/r}/\sqrt h$.

Suppose now that $\ell>C_0\sqrt h$ and $l\geq C_0^2$, and let $d_i=C_0(hr_i)^{2/3}\ell^{-1/3}$. These are the widths of the transition regions near the two turning points, and they satisfy $d_i\leq CC_0^{-1/3}\min(r_i,\ell)$. On the interval $[r_1+d_1,r_2-d_2]$ we consider $\zeta=\tilde q_\xi/\tilde q^{3/2}$ and $\Gamma=\sqrt{\tilde q}\psi^2+h^2\psi_\xi^2/\sqrt{\tilde q}$. By differentiation,
\[
 (\Gamma+h^2\zeta\psi\psi_\xi/2)_\xi=h^2\zeta_\xi\psi\psi_\xi/2,\qquad 2h|\psi\psi_\xi|\leq\Gamma.
\]
At distance $y\leq\ell/2$ from $r_i$ we have $|\zeta|+y|\zeta_r|\leq C(r_i+y)/\sqrt\ell\,y^{3/2}$. If we integrate this from $y=d_i$, we get $h(\sup|\zeta|+\int|\zeta_\xi|d\xi)\leq CC_0^{-1/3}$, and so $\Gamma$ varies by at most a bounded factor. To bound $\Gamma$ itself, we test the equation with $\psi$ times the square of a cutoff function supported in the middle half of the interval between $r_1$ and $r_2$. On the middle third this gives $\int h^2\psi_\xi^2d\xi\leq C\ell^2$. Hence $\int\Gamma d\xi\leq C\ell$ there, and $\Gamma\leq C$ on $[r_1+d_1,r_2-d_2]$. We conclude that $\psi^2\leq C/\sqrt{\tilde q}$ on this interval.

Near $r_i$ we use the variable $\eta=(\xi-\log r_i)r_i/d_i$. For $|r-r_i|\leq d_i$ the equation becomes $\psi_{\eta\eta}=O(1)\psi$, where the constant depends on $C_0$. At the inner end we have $\psi^2+\psi_\eta^2\leq C/\sqrt{\ell d_i}$ since $\Gamma\leq C$, and therefore $\psi^2\leq C/\sqrt{\ell d_i}$ for $|r-r_i|\leq d_i$. Outside $[r_1-d_1,r_2+d_2]$ we have $-\tilde q\geq c\ell d_i$, and a comparison argument shows that $\psi$ decays exponentially in $|\eta|$, where $dr=(d_i/r_i)r\,d\eta$ and $d_i/r_i$ is small.

We can now add up the contributions. The two ends contribute $O(1/\ell)$ to $\int\psi^4dr$, and the interval between them contributes at most $C\ell^{-1}\sum_i\log(\ell/d_i)\leq C\ell^{-1}\log(2/h)$. If $\ell\geq c_\delta$, then $r|\psi|^{8/3}\leq C_\delta|r-r_i|^{-2/3}$ on the half of the interval next to $r_i$, and its integrals over the ends are $O_\delta(d_i^{1/3})$. This proves both estimates.
\end{proof}

The next lemma bounds the density of all orbitals whose levels lie in a window around the Fermi level.

\begin{lemma}\label{L:win}
For $h\leq w\leq1/8$ and $\mu=-1/2+O(\beta+h)$ the density $\rho^{(w)}$ of the orbitals with $|E_{jl}-\mu|\leq w$ satisfies
\[
 \int\rho^{(w)}dx\leq Cn^3w,\qquad
 \int\rho^{(w)}(r^{-1}+r^{-2})dx+\nm{\rho^{(w)}}_2\lle n^3w .
\]
\end{lemma}
\begin{proof}
We cover the window by $O(w/h)$ intervals of length $h$. By Lemma~\ref{L:kep} each of them contains $O(1)$ levels for each $l\leq Cn$, and \eqref{r2} gives the bounds for the integrals. For the $L^2$ norm, consider one interval with midpoint $E$, and let $j_0=n/\sqrt{-2E}$. Its levels satisfy $l\leq j_0+C(1+s)$. If $l<j_0-C(1+s)$, then $\ell^2\geq c(j_0-l)/n$, as one sees by evaluating $\tilde q$ at $-1/2E$. The density of a subshell is $(4l+2)U^2/4\pi r^2$. By Lemma~\ref{L:amp} its $L^2$ norm is $\lle n(n/k)^{1/4}$ with $k=\lfloor j_0-l\rfloor$ in the second case, and $\lle n^{5/4}$ for the $O(1+s)$ remaining values of $l$. The sum of these norms is therefore
$\lle n\sum_{k=1}^{Cn}(n/k)^{1/4}+n^{5/4}(1+s)\leq Cn^2$. Finally, for the bounded $l$ that were excluded in Lemma~\ref{L:amp} the squared norm is at most $Cn^3\ip{r^{-3/2}}\lle n^{15/4}$ by \eqref{class} and \eqref{r2}.
\end{proof}

\section{Regular pairs}\label{sec:count}
The results of Sections~\ref{sec:mb} and~\ref{sec:gap} apply when a single subshell is partly filled and few other levels are close to it. In this section we show that this is the typical situation.

Let $\bar s=\max(1,s)$ and fix $\delta,\kappa>0$. We call $(N,Z)$ \textit{regular} if the following three conditions hold. First, the minimisers have exactly one partly filled subshell $A=(j,L)$. Second, $L/j$ and $t/g$ lie in $[\delta,1-\delta]$, where $t$ is the number of electrons in $A$. Third, for every $0<w\leq Z/n$ the number of other subshells $(j',l)$ with $|ZE_{j'l}-ZE_A|\leq w$ is at most $n^\kappa\bar s w/n^2$.

\begin{proposition}\label{P:reg}
For any sufficiently small $\kappa>0$ and any $\eta>0$, one can choose $\delta>0$ so that, for large $N_0$, at least a fraction $1-\eta$ of the integers in Theorem~\ref{T2} and of the pairs in Theorem~\ref{T3} are regular. If we also require $L/j\leq z_0$ for fixed $0<z_0<1$, the fraction is at least $z_0^2-\eta$.
\end{proposition}

The proof compares minimisers for different pairs, and for this we need a fixed value of $n$. We therefore let $n=(3N_0/2)^{1/3}$ for all $N\in[N_0,2N_0]$, while the units contain the charge in question. This changes $n$ by a bounded factor and only affects the constants in Section~\ref{sec:one}. When we use \eqref{ang}, we first apply it with $(3N/2)^{1/3}$ in place of $n$ and then change the units.

\subsection{Comparison of two minimisers}
For $i=1,2$ let $\gamma_i$ be a minimiser for $(N_i,Z_i)$ with density $\rho_i$, potential $u_i$ and Fermi level $\mu_i$, where $Z_1\asymp Z_2$. Let $y=\cn{\rho_2-\rho_1}$ and $\tau=|\log(Z_2/Z_1)|$. If we change the density from $\rho_1$ to $\rho_2$ at fixed $Z$, then each $ZE_{jl}$ near the Fermi level moves by at most $Cy$. This follows by differentiation along the segment between the densities, since $\cn{U_{jl}^2}\leq C$.

If the charges are equal, $Z_1=Z_2=Z$, then the sum of the two first variation inequalities is
\begin{equation}\label{conv}
 y^2\leq Z(\mu_2-\mu_1)(N_2-N_1).
\end{equation}
For different charges we suppose that $\mu_1=E_A$ in the first field and $|\mu_2-E_A|\leq d$ in the second. Let $\beta=n^3/Z_1$, and let $\mathfrak m(w)$ be the number of orbitals whose levels in the first field are within $w$ of $\mu_1$. Then, for small $\tau$ and $d$,
\begin{equation}\label{resp}
 y^2\leq CZ_1\{w\,\mathfrak m(4w)+n^3(\beta\tau)^2\log n\},\qquad
 w=C(\beta\tau+y/Z_1+d).
\end{equation}

To prove this, let $\mathfrak t_1=\tr[(H_{u_1}-\mu_1)(\gamma_2-\gamma_1)]\geq0$ and $\mathfrak t_2=\tr[(H_{u_2}-\mu_2)(\gamma_1-\gamma_2)]\geq0$, where $H_{u_i}$ is formed with the charge $Z_i$. Then
\[
 \mathfrak t_1+\mathfrak t_2+y^2/Z_1=\tr[(v+\mu_2-\mu_1)(\gamma_2-\gamma_1)],\qquad
 v=(Z_1^{-1}-Z_2^{-1})\rho_2*|x|^{-1}.
\]
Here $|v|\leq C\beta\tau$ and $|\mu_2-\mu_1|\leq d+C(\beta\tau+y/Z_1)$, so $|v+\mu_2-\mu_1|\leq w$. We divide the levels of $H_{u_1}$ into those below, equal to and above $\mu_1$. In the first and third parts the diagonal blocks of $\gamma_2-\gamma_1$ have a fixed sign, so the three diagonal blocks contribute at most $\mathfrak t_1/4+w\,\mathfrak m(4w)$.

We now consider the remaining blocks. For orbitals $q,q'$ in different parts let $k_{qq'}$ be the larger of $|E_q-\mu_1|$ and $|E_{q'}-\mu_1|$. Since $\gamma_2^2\leq\gamma_2$ and $(1-\gamma_2)^2\leq1-\gamma_2$, summation over the orbital nearer to $\mu_1$ gives $\sum k_{qq'}|(\gamma_2)_{qq'}|^2\leq2\mathfrak t_1$. By the Cauchy--Schwarz inequality it is therefore enough to show that $\sum|v_{qq'}|^2/k_{qq'}\leq Cn^3(\beta\tau)^2\log n$. Because $v$ preserves $l$, we have $k_{qq'}\geq ch$ by Lemma~\ref{L:kep}. By Lemma~\ref{L:win} there are $O(n^3w')$ orbitals with $|E_q-\mu_1|\asymp w'$ for $h\leq w'\leq c$, and for each of them the sum over $q'$ is $O((\beta\tau)^2)$ by Bessel's inequality. If $k_{qq'}>c$, we argue in the same way, using that one of the two orbitals is among the $O(n^3)$ orbitals at or below $\mu_1$. This proves \eqref{resp}.

\begin{proof}[Proof of Proposition~\ref{P:reg}]
By Lemma~\ref{L:dens} all shells between $n$ and $2^{1/3}n$, apart from $O(\bar s)$ of them, are empty for $N=N_0$ and full for $N=2N_0$. The numbers of orbitals in their subshells add up to $N_0+O(\bar sn^2)$, and to $z_0^2N_0+O(\bar sn^2)$ for the subshells with $L/j\leq z_0$.

We first consider real $N$ and claim that every number in $[0,g]$ is the occupation of $A$ in a minimiser for some $N$. For fixed $N$ and $Z$ the minimisers have the same $H_u$, so the possible occupations of $A$ form an interval. Moreover, the set of all triples of $N$, $Z$ and an occupation of $A$ is closed. To see this, note that the minimal energy is convex in $N$ and concave in $Z$, hence continuous. By \eqref{class} and the kinetic bound the occupied orbitals of the invariant minimisers for a convergent sequence of pairs lie in a compact subset of $L^2$, so a subsequence converges to a minimiser. The potentials converge uniformly by \eqref{class}, and since the negative levels of given $l$ are simple, the projections onto the subshells converge too. Suppose now that some occupation were omitted. Then the sets of $N$ with smaller and with larger occupations would be disjoint nonempty closed sets with union $[N_0,2N_0]$, which is impossible. This proves the claim.

Suppose that $\mu=E_A$, that no other level equals $E_A$, and that $A$ contains an integer number $t$ of electrons with $0<t<g$. Then all other subshells are full or empty, and $N$ is an integer. Since $N$ determines the density, different pairs $(A,t)$ give different $N$. The conditions $L/j,t/g\in[\delta,1-\delta]$ exclude $O(\delta N_0+n^2)$ values of $N$. It is therefore enough to prove the bound in the definition of a regular pair whenever $\mu=E_A$, except for subshells $A$ with a small proportion of the orbitals.

\smallskip
\textit{Bounded $s$.} We first suppose that $s$ is bounded. For $A=(j,L)$ we take $n=j$ and $s=j^4/Z$. If $\mu=E_A$, then $N=2n^3/3+O(n^2)$. By Lemma~\ref{L:ang} the shell of $A$ contains $O_\delta(w/n^2)$ other subshells within $w$ of $ZE_A$, since $L\geq\delta n$. For $w\geq cn^3$ the bound holds because only $O(1)$ shells with $O(n)$ subshells are relevant. If $s$ is sufficiently small, different shells are at distance at least $ch$, and nothing remains to be proved. If $s$ is bounded below, then \eqref{lev} gives
\begin{equation}\label{height}
 (E_{n+i,l}+1/2)/\beta=\int u_0\,d\nu_0+i/s+G(l/(n+i))+o(1)
\end{equation}
for bounded $i$. We leave out those $L$ for which $G(L/n)$ lies within $\xi$ of $i/s$ or of $i/s+G(1)$ for one of the $O(1)$ relevant values of $i$. They have $O(\xi n^2+n)$ orbitals in each shell, because $G'(z)\geq cz$. For the other $L$ all levels within $c_\xi n^3$ of $ZE_A$ have ratios $l/(n+i)$ in a compact subinterval of $(0,1)$, and by \eqref{ang} the distances between consecutive levels $ZE_{n+i,l}$ in one shell are $\asymp_\xi n^2$. In particular there are $O_\xi(n+w/n)$ orbitals within $w\leq c_\xi n^3$ of $ZE_A$. It remains to exclude levels of other shells within $n^{2-\kappa/2}$ of $ZE_A$.

To do this, we fix another shell $n+i$ and an integer $k_0$, and we ask how often this shell can have a level very close to that of $A$. Suppose that it has a level within $n^{2-\kappa/2}$ of $ZE_{n,L}$ when $\mu=E_{n,L}$, and also one within $n^{2-\kappa/2}$ of $ZE_{n,L+k}$ when $\mu=E_{n,L+k}$, where $1\leq k\leq k_0$. Let $y$ be the distance between the two densities. Then $Z|\mu_2-\mu_1|\leq C_{k_0}n^2+Cy$ and $|N_2-N_1|=O(n^2)$, so \eqref{conv} gives $y=O_{k_0}(n^2)$. Hence only orbitals within $O_{k_0}(n^2)$ of $ZE_A$ change their occupation. This means that $|N_2-N_1|=O_{\xi,k_0}(n)$, and a second application of \eqref{conv} gives $y=o(n^2)$. In the first field the two levels of the shell $n+i$ are therefore at distance $O_{k_0}(n^2)$, and their angular momenta differ by a bounded integer $k'$.

Let $z=L/n$ and $G(z')=G(z)-i/s$. By \eqref{ang} we have $kG'(z)-k'G'(z')=o(1)$, so $kG'(z)/G'(z')$ is within $o(1)$ of an integer. We show that this is rare. Pairing $\theta$ with $\pi-\theta$ in \eqref{I}, we find
\[
 G'(z)=\frac4{3\pi^2}\int_0^\pi\bigl(2za_\theta^{-1/2}-za_\theta^{1/2}\bigr)\sin^2\theta\,d\theta,\qquad a_\theta=\sin^2\theta+z^2\cos^2\theta .
\]
Both summands are concave in $z$, the second strictly for almost every $\theta$, so $1/G'$ is strictly convex. The derivative of $\log(G'(z)/G'(z'))$ with respect to $G(z)$ is $(1/G')'(z')-(1/G')'(z)$, which is bounded away from zero since $|z-z'|\geq c$. Hence for each $k\leq k_0$ the ratio is within $o(1)$ of an integer for only $o(n)$ values of $L$, uniformly in $s$. The other values of $L$ for which the shell $n+i$ has a level within $n^{2-\kappa/2}$ of $ZE_A$ differ by more than $k_0$, so there are at most $n/k_0+1$ of them. We choose first $\xi$ and then $k_0$ according to $\eta$. This proves the proposition for Theorem~\ref{T2}, and for Theorem~\ref{T3} if $Z_0\geq N_0^{4/3}$.

\smallskip
\textit{Unbounded $s$.} Now let $Z_0<N_0^{4/3}$ and $s_*=n^4/Z_0$, so that $1\leq s_*\leq n^{1/2-\eps}$ for large $n$, after a decrease of $\eps$ if necessary. In this range we average over the charge. We fix $A$ with $L/j\in[\delta,1-\delta]$. For an integer $Z\in[Z_0,2Z_0]$ let $\beta=n^3/Z$, and let $\mathfrak M(w)$ be the number of other subshells that are within $w$ of $ZE_A$ for some real $N\in[N_0,2N_0]$ with $\mu=E_A$. Let $w\leq C_0n^3/s_*$, where the constant $C_0$ is large enough for all changes of units. The shell of $A$ contributes $O_\delta(w/n^2)$ by \eqref{ang}. For $A'=(j+i,l)$ with $i\neq0$ we write
\[
 E_{A'}-E_A=\tfrac12n^2(j^{-2}-(j+i)^{-2})+\beta\varpi,\qquad
 \varpi=[u]_{A'}-[u]_A+O(\beta+h).
\]
If $A'$ is counted in $\mathfrak M(w)$, then $|i|\leq Cs_*$ and $|\varpi|\leq C\delta_i$, where $\delta_i=|i|/s_*$. In this case we also have $|l/(j+i)-L/j|\leq C_\delta\delta_i$. Indeed, replacing $(j+i)^2/n^2$ by $j^2/n^2$ changes $[u]_{A'}$ by $O(|i|h)$, and for equal $a$ we can use \eqref{lev} and Lemma~\ref{L:ang}. Thus for each $i$ only $O_\delta(n\delta_i)$ values of $l$ occur, for all charges together.

The next step is to show that a given $A'$ can be counted only for charges that are close to each other. Suppose that $b_0\geq1$ and that $\mathfrak m(w')\leq n^\kappa(n^3w'+b_0)$ for $w'\leq c$ whenever $\mu=E_A$ and $Z$ belongs to a certain set of charges. Let $A'$ be counted at two charges $Z_1,Z_2$ of this set. We apply \eqref{resp} with $d=0$, where $y=O(n^3)$ by \eqref{class}. Since $Z_1\beta=n^3$, it gives
$y^2\leq Cn^\kappa\{n^6\beta\tau^2\log n+\beta y^2+n^3\tau b_0+yb_0\}$
and hence $y\leq n^{2\kappa}(n^3\sqrt\beta\,\tau+\sqrt{n^3\tau b_0}+b_0)$.

We divide the formula for $E_{A'}-E_A$ by $\beta$ and subtract its values at the two charges. The left side changes by $O(w/n^3)$, and the first term on the right by an amount $\asymp\delta_i\tau$. The change of $\varpi$ has two sources. For fixed $u$ we have $\partial_\beta(\beta\varpi)=\ip u_{A'}-\ip u_A$, so $\varpi$ changes by $O((\beta+h)\tau)$ by \eqref{lev}. For fixed $\beta$ the derivative of $\varpi$ along the segment between the densities is the Coulomb pairing of $n^{-3}(\rho_2-\rho_1)$ with $U_{A'}^2-U_A^2$. By \eqref{cou} the change is at most $C_\delta yn^{-3}\sqrt{\delta_i}$, since $|a-a'|+|e^2-e'^2|=O_\delta(\delta_i)$ and $\sqrt h\leq1/s_*\leq\delta_i$. Altogether $\delta_i\tau\leq C_\delta\{w/n^3+(\beta+h)\tau+yn^{-3}\sqrt{\delta_i}\}$.

Since $(\beta+h)/\delta_i\leq Cn^{-2\eps}$, the second term and the part $n^{2\kappa}\sqrt{\beta\delta_i}\,\tau$ of the third can be absorbed if $\kappa$ is small. The part with $\sqrt{n^3\tau b_0}$ is at most a small multiple of $\delta_i\tau$ plus $C_\delta n^{4\kappa}b_0/n^3$. This gives
$\tau\leq C_\delta(w+n^{5\kappa}b_0)/n^3\delta_i$.
So the number of charges of the set at which $A'$ is counted is at most $1+O_\delta(Z_0(w+n^{5\kappa}b_0)/n^3\delta_i)$. When we sum over the $O_\delta(n\delta_i)$ values of $l$ and the $O(s_*)$ values of $i$, and add the contribution of the shell of $A$, we get
\begin{equation}\label{mean}
 Z_0^{-1}\sum_{Z}\mathfrak M(w)\leq C_\delta s_*n^{-2}(w+n^{5\kappa}b_0),
\end{equation}
where the sum is over the charges of the set. Here the summands $1$ contribute $O_\delta(ns_*/Z_0)$, which is less than the term with $b_0\geq1$.

We use \eqref{mean} twice, with $\kappa$ so small that $12\kappa<2\eps$. The first application improves the bound for $\mathfrak m$, and the second gives the result. By Lemma~\ref{L:win} the hypothesis holds for all charges with $b_0=n^2$. Let $w_*=n^{2-\kappa/2}/s_*$. By Markov's inequality at the dyadic multiples of $w_*$, all charges outside a proportion $O_\delta(n^{-\kappa/2}\log n)$ satisfy $\mathfrak M(w)\leq C_\delta n^{\kappa/2}s_*n^{-2}(w+n^{2+5\kappa})$ for $w_*\leq w\leq C_0n^3/s_*$. For these charges $\mathfrak m(w')\leq Cn(1+\mathfrak M(\max(w_*,Zw')))\leq C_\delta(n^{3+\kappa/2}w'+s_*n^{1+11\kappa/2})$ if $w'\leq h$, and for $w'>h$ we use Lemma~\ref{L:win}. Thus the hypothesis holds for them with $b_0=s_*n^{1+6\kappa}$.

For this value of $b_0$ we have $n^{5\kappa}b_0/w_*=s_*^2n^{-1+23\kappa/2}=o(1)$. Hence the average in \eqref{mean} at $w=w_*$ is $O_\delta(n^{-\kappa/2})$, and $\mathfrak M(w_*)=0$ outside a proportion $o(1)$ of the charges. A second application of Markov's inequality gives $\mathfrak M(w)\leq n^{3\kappa/4}s_*w/n^2$ for $w\geq w_*$, again outside a proportion $o(1)$. This is the required bound, since the factor $n^{\kappa/4}$ allows for the changes of units. Summing the exceptional proportions over $A$ with weights $g$, we obtain the proposition.
\end{proof}

\section{Eliminating the closed subshells}\label{sec:mb}
We now turn to the full many-electron Hamiltonian. The aim of this section is to show that the closed subshells and the empty orbitals above them influence the electrons in the open subshell only in a simple way, through a shift of the one-electron energies. The second difference $D$ is of the order of $\J$, the energy of a single repulsion, so in the end all errors in $D$ have to be small compared with $\J$.

\subsection{The active space and the core}
We choose an active space $\cA$ and a core $\cC$ in one of two ways. For a regular pair, and in Theorem~\ref{T1} with $s\leq n^{-\eps}$, the space $\cA$ is the subshell $A$ and $\cC$ consists of the lower subshells. In Section~\ref{sec:red} the space $\cA$ also contains the subshells $(n+1,l)$ with $l\leq\sqrt n$, and the levels are separated as in Lemma~\ref{L:cr}. All other orbitals are called virtual. Core and virtual orbitals are called inactive.

We write $g_*=\dim\cA$, we write $|\cC|$ for the dimension of the core, and we let $d_0=\bar s/n$, $K_*=g_*^2/n+sn$, and $\hat n=n$ if $\cA=A$, $\hat n=n^{3/2}$ otherwise. For regular pairs $a\lle b$ also allows factors $n^{C\kappa}$, where $\kappa$ is the exponent of Section~\ref{sec:count}, which is chosen small in terms of $\eps$.

If $\cA=A$, the orbitals and levels are those of $H_u$ for a minimiser averaged over rotations and spin, whose density is $\rho_\cC+\vartheta\rho_A$ with $\vartheta=t/g$. In Theorem~\ref{T1} we also use the minimisers with $|\cC|$ and $|\cC|+g$ electrons, for which $\vartheta=0$ and $\vartheta=1$. The units and orbitals are kept fixed when the number of electrons is changed. The field in Section~\ref{sec:red} is specified there.

For a space $B$ of orbitals let $\gamma_B$, $\rho_B$ and $X_B$ be its projection, density and exchange operator, where $X_B(x,y)=\gamma_B(x,y)/|x-y|$. We correct the levels near the Fermi level by the exchange with the core: let $\lambda_q=ZE_q-\ip{X_\cC}_q$ for $|E_q-E_A|\leq1/8$, and $\lambda_q=ZE_q$ otherwise. For inactive $q$ let $\Delta_q=|\lambda_q-\lambda_A|$, and let $\Delta$ be the infimum of these numbers. Thus $\Delta$ is a lower bound for the energy that each excitation costs. Sums over orbitals include integrals over the continuous spectrum.

The following lemma collects what we need about the orbitals.

\begin{lemma}\label{L:in}
We have $\Delta\gge g_*/d_0\gg K_*$, and $\lambda_q<\lambda_A$ for the core and $\lambda_q>\lambda_A$ for the virtual orbitals. Let $\rho_\Lambda$ be the density of a union of inactive subshells with $\Delta_q\leq\Lambda\leq Z/8$. Then
\begin{equation}\label{mom}
 \int\rho_\Lambda/r\lle d_0\Lambda,\qquad\int\rho_\cA/r\leq Cg_*,\qquad\int\rho_\cC/r\leq Cn^3,
\end{equation}
and $\rho_\Lambda*|x|^{-2}$, $\rho_\cA*|x|^{-2}$, $\rho_\cC*|x|^{-2}$ are $\lle\Lambda,\hat n,n^4$, respectively. If the subshells belong to the core and $\Lambda\leq Z/n$, then $(\int\rho_\Lambda/r)^2\lle K_*\Lambda$. If each of $\rho,\rho'$ is one of these densities or the density of a union of active subshells, then
\begin{equation}\label{double}
 \iint\rho(x)\rho'(y)|x-y|^{-2}dx\,dy\lle\int\rho/r\int\rho'/r .
\end{equation}
This also holds if $\rho=|f|^2$ for a unit vector $f\in\cA$. Moreover $0\leq X_\cC\leq C\min(n^2,nr^{-1/2})$, and if $l$ is fixed and $j/n\to1$, then
$\ip{X_\cC}_{jl}-\ip{X_\cC}_{j0}=o(n)$.
\end{lemma}
\begin{proof}
\textit{The bound for $X_\cC$.} By scaling, $|x-y|^{-1}=C\int_0^\infty\int1_b(x)1_b(y)\,dz\,\varrho^{-5}d\varrho$, where $1_b$ is the indicator function of the ball $b$ with centre $z$ and radius $\varrho$. Thus $X_\cC$ is the corresponding integral of the operators $1_b\gamma_\cC1_b$, each of which is at most $1_b$ times the minimum of $1$ and its trace. By \eqref{class} the trace is at most $C\varrho^3\min(n^6,n^3(|z|+\varrho)^{-3/2})$, and $|z|+\varrho\geq|x|$ if $x\in b$. With $D_x=\min(n^6,n^3|x|^{-3/2})$ we get $X_\cC\leq C\int_0^\infty\varrho^{-2}\min(1,\varrho^3D_x)\,d\varrho=CD_x^{1/3}$. In particular $\ip{X_\cC}_q\leq Cn$ near the Fermi level.

\textit{Exchange for fixed $l$.} Now let $l$ be fixed. For the operator $T$ in the proof of Lemma~\ref{L:ang} we have $\nm{(T-1)U_{jl}}=O(h)$, and $TU_{jl}$ is asymptotic to a multiple of $U_{j,l+1}$, so we can choose signs with $\nm{U_{jl}-U_{j0}}\to0$. Averaging over the magnetic quantum number, we see that $\ip{X_\cC}_{jl}$ is the expectation in $U_{jl}/\sqrt{4\pi}r$ of the operator whose kernel is that of $X_\cC$ for one spin times the Legendre polynomial $P_l(x\cdot y/|x||y|)$. By the addition theorem multiplication by this factor maps positive contractions to positive contractions and preserves the diagonal, so the new operator satisfies the same bound. Hence replacing $U_{jl}$ by $U_{j0}$ and restricting both variables to $r>\delta$ changes the expectation by $o(n)+O(n\delta^{1/4})$. The balls with $\varrho>C_0/n$ contribute $O(n/C_0)$. For the remaining $x,y$ we have $|x-y|\leq2C_0/n$, $|\gamma_\cC(x,y)|\leq C_\delta n^3$ and $1-P_l=O_{\delta,C_0}(n^{-2})$, so the difference between the kernels for $l$ and $0$ defines an operator of norm $O_{\delta,C_0}(n^{-1})$. We let first $n\to\infty$, then $C_0\to\infty$ and then $\delta\to0$, and obtain the last assertion.

\textit{The gap $\Delta$.} For regular pairs and in Section~\ref{sec:red} the levels $ZE_q$ have distance $\gge n^2/\bar s$ from $ZE_A$, which exceeds the exchange terms $O(n)$. If $s\leq n^{-\eps}$, then other shells are at distance at least $cZ/n$, and within the shell of $A$ the distance is at least $cn|l(l+1)-L(L+1)|$ by Lemma~\ref{L:ang}. This exceeds the exchange terms if $l$ or $L$ is large, and for bounded $l$ and $L$ the exchange terms differ by $o(n)$. This proves the assertions about $\Delta$ and the signs. We also note for later use that, by Lemma~\ref{L:kep}, distinct levels $ZE_q$ of equal $l$ near the Fermi level are at distance at least $cZ/n$.

\textit{The moments of $\rho_\Lambda$.} A subshell $(j,l)$ near the Fermi level contributes $O(l+1)$ to $\int\rho_\Lambda/r$ and, by \eqref{r2}, $\lle n$ to $\int\rho_\Lambda/r^2$. For $\Lambda\geq cZ/n$ the bounds for both integrals follow from Lemma~\ref{L:win}, applied to a window enlarged by $O(n/Z)$. Let $\Lambda<cZ/n$. For regular pairs there are $\lle\bar s\Lambda/n^2$ subshells, and $\bar s\leq n$. If $s\leq n^{-\eps}$, we sum over the $l\neq L$ with $|l(l+1)-L(L+1)|\leq C\Lambda/n$. The sum of $l+1$ is $O(\Lambda/n)$, and in the core $l<L$. In Section~\ref{sec:red} only boundedly many shells occur. For $\Lambda\leq cn^3$ the values of $l(l+1)$ in each of them lie in an interval of length $O(\Lambda/n)$ by \eqref{ang}, and $\Lambda\geq cn^2$. For larger $\Lambda$ we use all $O(n^2)$ orbitals of these shells. In each case we obtain $\int\rho_\Lambda/r\lle d_0\Lambda$ and $\int\rho_\Lambda/r^2\lle\Lambda$.

For subshells of the core we also have to bound the square of the first integral. In the core this integral is at most $Cg_*^2$ if $s\leq n^{-\eps}$ and $\Lambda<cZ/n$, because $l<L$. If $s\leq n^{-\eps}$ and $cZ/n\leq\Lambda\leq Z/n$, then its square is $\lle n^4\leq Csn\Lambda$. In the other cases it is $\lle n^2$, and $n^2d_0\leq CK_*$ since $g_*\asymp n$.

\textit{The double integral.} Let $\rho$ and $\rho'$ be as in \eqref{double} and let $\rho'$ be radial. The average of $|x-y|^{-2}$ over the directions of $y$ is $(2rr')^{-1}\log((r+r')/|r-r'|)$ with $r'=|y|$. It is at most $C\max(r,r')^{-2}$ if $r'\notin[r/2,2r]$, and at most $C(rr')^{-1}\log n$ if $r'\in[r/2,2r]$ and $|r-r'|\geq n^{-12}r$. The range $|r-r'|<n^{-12}r$ contributes $O(n^{-6}\log n)$ to the integral over $y$, uniformly in $x$, since $\rho'\leq Cn^6\exp(-cr/2)$ there by \eqref{class}. All orbitals in question have $\ip{1/r}\geq c$. This proves \eqref{double}. The same estimates bound $\rho'*|x|^{-2}$ by $\int\rho'/r^2$ up to $\lle$, and for the core we use \eqref{class}.
\end{proof}

\subsection{The Hamiltonian relative to the core}
We use the language of second quantisation and describe the state of the closed subshells by its excitations. Let $a$, $p$ and $d$ be the annihilation fields of active electrons, virtual electrons and core holes, so that the electron field is $a+p+d^*$. In products of two fields at one point we sum over the common spin. The virtual electrons and the holes are called excitations, with annihilators $a_q$ and number operators $N_p$ and $N_d$. We define
\begin{gather*}
 K=\sum_q\Delta_qa_q^*a_q,\qquad \Nh=N_p+N_d,\qquad Q=N_p-N_d,\qquad n_{\cA}=a^*a,\\
 Y=dp,\qquad R=p^*p-d^*d+Y+Y^*,\qquad M=a^*p+da.
\end{gather*}
Let $N_B$ be the number of electrons in an active subshell $B$, let $N_{\cA}=\int n_{\cA}$ be the sum of these numbers, and let $W$ be the Coulomb repulsion of the active electrons. We restrict all operators to $|Q|\leq Cg_*$, which suffices because $N_{\cA}+Q=N-|\cC|$.

For vectors $\Psi$, normalised or not, we write $\ip T_\Psi=\ip{\Psi,T\Psi}$. For densities with operator values $(\cdot,\cdot)$ is the Coulomb integral with the factors in the given order, and $\cn{\rho\Psi}^2=\ip{(\rho^*,\rho)}_\Psi$. Colons denote normal order relative to the core and $\dG$ second quantisation.

The total density is $\rho_\cC+n_{\cA}+R+M+M^*$. The contractions with the core give the direct field and $-X_\cC$. With $\bar n=n_{\cA}-\vartheta\rho_A$ we have, up to a constant,
\begin{align*}
 \Hh:=H/\J-\lambda_AN&=\lambda_\cA+W+H_\cC+H',\\
 H_\cC&=K-{:}\dG(X'){:}+\tfrac12{:}(R,R){:},\\
 H'&=(\bar n,R)+{:}(M+M^*,\bar n+R){:}\\
 &\quad+\tfrac12{:}(M+M^*,M+M^*){:}-X_{\mathrm{mix}},
\end{align*}
where $N$ is the total number of electrons, $X'$ is the part of $X_\cC$ between inactive orbitals without the diagonal terms included in $\lambda_q$, and $X_{\rm mix}$ is the second quantisation of the part of $X_\cC$ between active and inactive orbitals. If $\vartheta=0$, then $\lambda_\cA=\sum_B\bar\lambda_BN_B$ with $\bar\lambda_B=\lambda_B-\lambda_A$. If $\cA=A$ and $\vartheta=t/g$, then $\lambda_\cA=-tF^0N_A$. In this decomposition $\lambda_\cA+W$ acts on the active electrons, $H_\cC$ acts on the excitations of the core, and $H'$ couples the two.

For $|Q|\leq Cg_*$ only finitely many electron numbers occur. By Hardy's inequality the forms below are closed and bounded below on $H^1$, and finite sums of products of one-electron functions are a form core. We prove the estimates for these, with the integrals over the continuous spectrum cut off, and they extend by density.

We measure the size of a state by the quantities $k_\Psi^2=\ip K_\Psi$, $u_\Psi=\nm{(1+\Nh)^{1/2}\Psi}$ and $b_\Psi=\cn{\bar n\Psi}$, and we write $R_0=p^*p-d^*d$. The basic estimates are
\begin{equation}\label{tools}
\begin{gathered}
 g_*\Nh+\Nh^2+(p^*p,d^*d)\lle d_0 K,\qquad
 \cn{Y\Psi}+\cn{M\Psi}\lle\sqrt{d_0}\,k_\Psi,\\
 \nm{(Y*|x|^{-1})(x)\Psi}\lle\sqrt{\bar s}\,k_\Psi,\qquad
 \nm{(M*|x|^{-1})(x)\Psi}\lle\sqrt{\hat n}\,\nm{\Nh^{1/2}\Psi}.
\end{gathered}
\end{equation}

We first prove the bounds for $\Nh$. The bound for $g_*\Nh$ holds since $K\geq\Delta\Nh$. By \eqref{mom} and since $n^3\leq d_0Z$, there are $\lle d_0\Lambda$ core orbitals with $\Delta_q\leq\Lambda$ for every $\Lambda$, so $K$ is $\gge N_d^2/d_0$ on states with $N_d$ holes. If $N_p\leq2N_d$, this bounds $\Nh^2$. Otherwise $N_p<2|Q|\leq Cg_*$, and the bound for $g_*\Nh$ suffices.

For the other estimates let $\phi_2$ be the field of a class of excitations with number operator $N_{\phi_2}$, let $\phi_1$ be a field with density $\rho_1$, and let $\phi_1^\sharp$ be $\phi_1$ or $\phi_1^*$. Since $\nm{\phi_1^\sharp(x)}\leq\sqrt{\rho_1(x)}$, the Cauchy--Schwarz inequality gives
\begin{equation}\label{pair}
\begin{aligned}
 \cn{\phi_1^\sharp\phi_2\Psi}^2&\leq\nm{\rho_1*|x|^{-1}}_\infty\ip{N_{\phi_2}}_\Psi,\\
 \nm{((\phi_1^\sharp\phi_2)*|x|^{-1})(x)\Psi}^2&\leq(\rho_1*|x|^{-2})(x)\ip{N_{\phi_2}}_\Psi .
\end{aligned}
\end{equation}
For distinct fields the second bound also holds for the adjoint of $\phi_1^\sharp\phi_2$ with $1+N_{\phi_2}$ in place of $N_{\phi_2}$, since the commutator of the two operators is at most the squared Hilbert--Schmidt norm of the coefficients. The bounds for $M$ follow with $\phi_1=a$.

For $Y$ we divide the values of $\Delta_q$ up to $Z/8$ into dyadic classes $(\Lambda/2,\Lambda]$, with one further class for $\Delta_q>Z/8$, for which we take $\Lambda=Z$. In each product $dp$ we take for $\phi_2$ the field with the larger $\Lambda$, and $p$ if both belong to the last class. Then $\rho_1$ is $\rho_\Lambda$, or at most $\rho_\cC+\rho_{Z/8}$ in the last class, and $\ip{N_{\phi_2}}_\Psi\leq Ck_\Psi^2/\Lambda$. The estimates now follow from Lemma~\ref{L:in} and Newton's theorem, since $n^3\leq d_0Z$ and $n^4/Z=s$. For $(p^*p,d^*d)$ we integrate $\nm{\phi_1(x)\phi_2(y)\Psi}^2/|x-y|$ with the same classes. Only $O(\log n)$ classes are not empty, since for very small $s$ no $\Delta_q$ lies between $Cn^3$ and $cZ/n$. This completes the proof of \eqref{tools}.

Two consequences will be used repeatedly. First, $(M^*,Y)$ and $ {:}(M^*,M){:}$ have matrix elements $\lle d_0 k_\Phi k_\Psi$ between $\Phi$ and $\Psi$. The contraction that is removed in the second operator is the second quantisation of $X_\cA\leq Cg_*$ on the virtual electrons. Second, we have
\begin{equation}\label{weak}
 |\ip{\Phi,{:}(R_0,M){:}\Psi}|\lle\sqrt{\hat n}\nm{\Nh^{1/2}\Phi}\nm{\Nh\Psi},
 \qquad | \ip{{:}(R_0,Y){:}}_\Psi|\lle\bar s k_\Psi^2/\sqrt n .
\end{equation}
To prove this, for $\phi=p,d$ we put the potential of $M$ or $Y$ between $\phi^*(x)$ and $\phi(x)$, apply \eqref{tools} to $\phi(x)\Psi$ and integrate in $x$. This gives the first bound. For the second let $\Psi_j$ be the component of $\Psi$ with $\Nh=j$. Since $\int k_{\phi(x)\Psi_j}^2dx\leq jk_{\Psi_j}^2$, the matrix element between $\Psi_{j-2}$ and $\Psi_j$ is $\lle\sqrt{(j-2)j\bar s}\,\nm{\Psi_{j-2}}k_{\Psi_j}$. It vanishes for $j=2$, and $\sqrt{(j-2)j}\leq2(j-2)$ for $j\geq3$. The sum is therefore $\lle\sqrt{\bar s}\,\nm{\Nh\Psi}k_\Psi$, and the bound follows from \eqref{tools}.

\subsection{Terms that create excitations}
The terms of the Hamiltonian that create excitations need more care, because they do not vanish on the unexcited core. Let $T$ be $(M^*,Y^*)$ or $ {:}(M^*,M^*){:}$, or the part that creates an excitation in the second quantisation of $X_\cC$, $X_\cA$ or $\rho_\cA*|x|^{-1}$ between active and inactive orbitals. Then
\begin{equation}\label{src}
 |\ip{\Phi,T\Psi}|\lle\sqrt{d_0g_*}\, k_\Phi u_\Psi .
\end{equation}

We begin with the first two operators. We group the terms by the largest class that occurs, as above, and move a creator $\phi_1^*$ of this class to the left. Apart from $|x-y|^{-1}$ the integrand is then $\phi_1^*(x)\phi_2^\sharp(x)\phi_3^\sharp(y)\phi_4^*(y)$, where $\phi_4^*$ also creates an excitation. In the last class we choose $\phi_4=p$ if $\phi_3$ or $\phi_4$ is an unrestricted virtual field. We apply \eqref{pair} to the last two factors and the Cauchy--Schwarz inequality in $x$. The square of the matrix element is at most
\[
 C\ip{N_{\phi_1}}_\Phi u_\Psi^2\iint\frac{\rho_2(x)\rho_3(y)}{|x-y|^2}dx\,dy
 \lle k_\Phi^2 u_\Psi^2\Lambda^{-1}\int\rho_2/r\int\rho_3/r .
\]
For $(M^*,Y^*)$ one of the two densities is active and the other is bounded by the largest class, so the last two integrals are at most $Cg_*$ and $\lle d_0\Lambda$, where $n^3\leq d_0Z$ is used in the last class. For $ {:}(M^*,M^*){:}$ both densities are active, and $g_*^2/\Delta\lle d_0g_*$. Moving the creators to the left can also produce the part of $X_\cA$ between core and virtual orbitals. The sum of its squared coefficients is at most $\tr X_\cA^2\lle g_*^2$ by \eqref{double}, and we divide by $\Delta$ again.

For the other operators let $X$ be $X_\cC$, $X_\cA$ or $\rho_\cA*|x|^{-1}$. We claim that for unit vectors $f\in\cA$
\begin{equation}\label{mix}
 \sum_q|\ip{q,Xf}|^2/\Delta_q\lle s/n ,
\end{equation}
where the sum is over the inactive orbitals. Since $X$ preserves angular momentum and the active subshells have different $l$, we may assume that $f$ belongs to one of them. Only $q$ of the same angular momentum contribute, so $\Delta_q\geq cZ/n$, because all active levels are within $O(n^2)$ of $ZE_A$. For $h\leq w\leq1/8$ let $\Pi$ be the projection onto the orbitals with levels within $w$ of $E_A$ and fixed angular and spin quantum numbers. It has rank $O(nw)$, and $\ip X_q\leq Cn$ for these orbitals. Hence $\nm{\Pi X\Pi}\leq Cn^2w$, and by positivity $\nm{\Pi Xf}^2\leq\nm{\Pi X\Pi}\ip X_f\leq Cn^3w$. For all levels together we have $\nm{Xf}^2\leq\nm X\ip X_f\leq Cn^3$. Division by $Zw$ and summation over dyadic $w$ prove \eqref{mix}, and \eqref{src} follows by summation over an orthonormal basis of $\cA$.

The part of $ {:}\dG(X'){:}$ that preserves the number of excitations is $\lle d_0K$ in absolute value. To see this, note first that its block with $\Delta_q<cZ/n$ vanishes, since distinct levels of equal $l$ are at distance $cZ/n$ and the diagonal terms are subtracted. A block with $\Delta_q\asymp Zw$ has norm at most $Cn^2w$, and $n^2/Z\leq d_0$. For the terms between two classes we use positivity of $X_\cC$ and the geometric mean of the two norms. If one of the levels has $\Delta_q<cZ/n$, this gives at most $C\sqrt{(n/\Delta)(n^2/Z)}\lle d_0$.

It remains to consider the operators $T$ that contain only creators of excitations, namely the part of $X_\cC$ between core and virtual orbitals and $(Y^*,Y^*)$. For these we claim that
\begin{equation}\label{src2}
 |\ip{\Phi,T\Psi}|\lle\sqrt{K_*}\, k_\Phi u_\Psi .
\end{equation}
Let $v$ be the coefficients of such an operator, and let $\Delta_{\max}$ be the largest $\Delta_q$ in the corresponding term. It is enough to show that $\sum |v|^2/\Delta_{\max}\lle K_*$. To see this, we move the creator belonging to $\Delta_{\max}$ to the left and use the Cauchy--Schwarz inequality. For the three other creators in $(Y^*,Y^*)$ we use that $\nm{\sum c_{ijk}a_i^*a_j^*a_k^*\Psi}^2\leq9u_\Psi^2\sum|c_{ijk}|^2$ for antisymmetric $c_{ijk}$. This follows from the anticommutator of the operator with its adjoint, in which the terms with two contractions are nonpositive.

For the exchange term we have $\Delta_{\max}\geq cZ/n$. Let $\Pi$ now be the projection onto all orbitals with levels within $w$ of $E_A$. Then $\tr(\Pi X_\cC\Pi)^2\leq Cn^2\tr(\Pi r^{-1/2}\Pi)^2\leq Cn^2\tr(\Pi/r)\lle n^5w$ by Lemmas~\ref{L:in} and~\ref{L:win}. Above $Z/8$ we use $\tr X_\cC^2\leq4\tr(-\nabla^2\gamma_\cC)\leq Cn^5$, which holds by Hardy's inequality. Division by $Zw$ gives $n^5/Z=sn\leq K_*$.

For $(Y^*,Y^*)$ consider the terms with $\Delta_{\max}\asymp\Lambda$, and let $\rho_\Lambda$ be the density of the core orbitals with $\Delta_q\leq\Lambda$. For $\Lambda\leq Z/n$ Bessel's inequality in the two virtual orbitals and \eqref{double} give $\sum|v|^2\lle(\int\rho_\Lambda/r)^2\lle K_*\Lambda$.

For larger $\Lambda$ we split the Coulomb kernel. Let $\Lambda=Zw$ with $w\geq h$, and let $w_1=\min(w,1)$. Then $\nm{\rho_\Lambda}_2\lle n^3w_1$ by Lemma~\ref{L:win} and \eqref{class}. We write $1/r=\zeta_1+\zeta_2$ with a smooth cutoff at a radius $\varrho$, so that $\nm{\zeta_1}_2^2\leq C\varrho$ and $\nm{\nabla\zeta_2}_2^2\leq C/\varrho$. By Bessel's and Young's inequalities $\zeta_1$ contributes at most $C\varrho\nm{\rho_\Lambda}_2^2$ to $\sum|v|^2$. For $\zeta_2$ let $i$ and $j$ be the core and virtual orbitals of the pair that contains the largest $\Delta_q$, so that $E_j-E_i\geq cw$. For real $f$ we have $[f,[H_u,f]]=h^2|\nabla f|^2$. Taking the trace with $\gamma_\cC$, we get
\[
 \sum_{i,j}(E_j-E_i)|\ip{j,fi}|^2\leq\tfrac12h^2\int\rho_\cC|\nabla f|^2 ,
\]
since the terms between core orbitals cancel and $E_j\geq E_i$ for all other $j$. We apply this to the real and imaginary parts of $\zeta_2*(\bar j'i')$, where $i',j'$ is the other pair, and sum over $j'$ by Bessel's inequality. The contribution of $\zeta_2$ is at most $Cw^{-1}h^2\iint\rho_\cC(x)\rho_\Lambda(y)|\nabla\zeta_2(x-y)|^2dx\,dy\leq C(w\varrho)^{-1}h^2\nm{\rho_\cC}_2\nm{\rho_\Lambda}_2$, where $\nm{\rho_\cC}_2\lle n^3$. With the choice $\varrho=h/\sqrt{ww_1}$ we obtain $\sum|v|^2\lle n^5w_1^{3/2}/\sqrt w$. After division by $Zw$ the sum over dyadic $w$ is $\lle sn\leq K_*$. This proves \eqref{src2}.

\subsection{The core and the active electrons}
With these estimates we can describe the ground state of the core and its coupling to the active electrons.

\begin{lemma}\label{L:core}
We have $\frac12K-H_\cC\lle K_*$, and $K-H_\cC\ll K$ on the vectors orthogonal to the vacuum. On the inactive Fock space $H_\cC$ has a unique ground state $\Xi$. It satisfies $Q\Xi=0$ and is invariant under rotations and spin rotations. Its energy $E_\cC$ is at most $0$, and $\ip K_\Xi\lle K_*\ll\Delta$. If $\Phi$ is orthogonal to $\Xi$, then $\ip{H_\cC-E_\cC}_\Phi\geq c\ip{K+\Delta}_\Phi$.
\end{lemma}
\begin{proof}
In $\frac12{:}(R,R){:}$ the repulsions of the virtual electrons and of the holes and the term $(Y^*,Y)$ are nonnegative. The other terms are $-(p^*p,d^*d)$, $ {:}(R_0,Y){:}$, $\frac12(Y,Y)$ and the adjoints of the last two. By \eqref{tools}, \eqref{weak}, \eqref{src2} and the bound for $ {:}\dG(X'){:}$ we have $\ip{K-H_\cC}_\Psi\lle\bar sk_\Psi^2/\sqrt n+\sqrt{K_*}\,k_\Psi u_\Psi$. Since $u_\Psi^2\leq\nm\Psi^2+k_\Psi^2/\Delta$ and $K_*\ll\Delta$, this proves the first inequality. If $\Psi$ is orthogonal to the vacuum, then $u_\Psi^2\leq2k_\Psi^2/\Delta$, which proves the second.

We can now locate the ground state. The expectation of $H_\cC$ in the vacuum is zero, and $H_\cC\geq\Delta/2$ on its orthogonal complement. Hence the spectrum of $H_\cC$ below $\Delta/2$ is one simple eigenvalue, and its eigenvector $\Xi$ is not orthogonal to the vacuum. Since $Q$ and the rotations commute with $H_\cC$ and leave the vacuum invariant, $\Xi$ has the stated symmetries. The first inequality bounds $\ip K_\Xi$. Averaging it with the inequality $H_\cC-E_\cC\geq\Delta/2$ on the orthogonal complement of $\Xi$, we get the last assertion.
\end{proof}

Let $P$ be the projection onto the tensor product of the active Fock space with $\Xi$, and let $\nm\Phi_K^2=k_\Phi^2+\Delta\nm\Phi^2$. For an active subshell $B$ let
$\Omega_B=(\rho_B,R)/\dim B$, and let $\Omega_B^X$ be the normally ordered second quantisation of $X_B/\dim B$ on the inactive orbitals. The next lemma shows that $H'$ is a small perturbation, and that on the range of $P$ it only shifts the energies of the active subshells.

\begin{lemma}\label{L:cpl}
Let $P\Phi=0$, let $\chi$ be a vector in the active Fock space with $\nm\chi\leq1$, and put $\Upsilon=\chi\otimes\Xi$ and $\theta_*=d_0\sqrt{K_*\hat n/g_*}$. Then
\begin{align*}
 |\ip{H'}_\Phi|&\ll\nm\Phi_K^2+b_\Phi^2,\\
 |\ip{\Phi,H'\Upsilon}|&\lle\nm\Phi_K\bigl[\sqrt{d_0}(b_\Upsilon+\sqrt{g_*})
 +\theta_*(1+b_\Upsilon/\sqrt{g_*})\bigr].
\end{align*}
These bounds hold for each term of $H'$ separately, and $\sqrt{d_0g_*}$ is needed only for the operators in \eqref{src}. Furthermore
\begin{equation}\label{ph}
 PH'P=P\Bigl(\sum_B N_B\ip{\Omega_B-\Omega_B^X}_\Xi
 -\vartheta g\ip{\Omega_A}_\Xi\Bigr).
\end{equation}
\end{lemma}
\begin{proof}
Let $\Psi$ be $\Phi$ or $\Upsilon$, and let $\ell_\Phi=\nm\Phi_K$ and $\ell_\Upsilon=\sqrt{K_*}$. By \eqref{tools} and Lemma~\ref{L:core} we have $\nm{\Nh^{1/2}\Psi}\lle\sqrt{d_0/g_*}\,\ell_\Psi$ and $\nm{\Nh \Psi}+\cn{Y\Psi}+\cn{M\Psi}\lle\sqrt{d_0}\,\ell_\Psi$, and $\nm\Phi\leq u_\Phi\lle\sqrt{d_0/g_*}\,\ell_\Phi$ and $u_\Upsilon\leq C$. For the operators in \eqref{src} and their adjoints we apply \eqref{src} with the two vectors in the corresponding order. By \eqref{weak} and $\nm{(\bar n*|x|^{-1})(x)}\leq Cg_*$, the terms with $R_0$ are $\lle d_0(1+\sqrt{\hat n/g_*})\ell_\Phi\ell_\Psi$, and the products of $M^*$ with $Y$ and $M$ are $\lle d_0\ell_\Phi\ell_\Psi$.

The products of $\bar n$ with $Y^*$ and $M^*$ are $\lle\sqrt{d_0}\,\ell_\Phi b_\Psi$, up to a contraction that is covered by \eqref{src}. For the products of $\bar n$ with $Y$ and $M$ applied to $\Upsilon$ we use the representation $|x-y|^{-1}=C\int f_z(x)f_z(y)dz$ with $f_z(x)=|x-z|^{-2}$, where $f_z$ is first replaced by bounded functions of compact support that increase to it. By the Cauchy--Schwarz inequality in $z$ the product with $Y$ is at most $C\nm\Phi b_\Upsilon\cn{Y\Xi}\lle\nm\Phi\sqrt{d_0K_*}\,b_\Upsilon$.

For the product with $M$ let $\gamma_\Xi$ be the one-particle density matrix of the excitations in $\Xi$, with the holes conjugated. For $M(f)=\int fM$ we have $\nm{M(f)(\chi'\otimes\Xi)}^2\leq2\nm{\chi'}^2\tr(\gamma_\Xi f\gamma_\cA f)$. This follows by expansion in active orbitals, since the one-particle density matrices of $\chi'$ for electrons and for holes lie between $0$ and $\nm{\chi'}^2$. For $f=f_z$ the integral of the trace over $z$ is the expectation of $\dG(X_\cA)$ on the excitations, up to a constant factor. It is at most $Cg_*\ip\Nh_\Xi\lle d_0K_*$, and we get the same bound as for $Y$. Since $\nm\Phi\lle\sqrt{d_0/g_*}\,\ell_\Phi$ and $g_*\leq C\hat n$, all these terms satisfy the second estimate. The first estimate follows from $d_0\sqrt{\hat n/g_*}\ll1$ and $2\ell_\Phi b_\Phi\leq\ell_\Phi^2+b_\Phi^2$.

It remains to compute $PH'P$. The terms of $H'$ that change $Q$ do not contribute. In $(\bar n,R)$ the term with $\vartheta\rho_A$ gives $-\vartheta g\ip{\Omega_A}_\Xi$. The other terms that preserve $Q$ have one active creator and one active annihilator. By invariance under rotations and spin their expectation in $\Xi$ is a multiple of the identity on each active subshell, since these are pairwise inequivalent. The trace over $B$ is $\ip{(\rho_B,R)}_\Xi$ for the direct term and $-\ip{{:}\dG(X_B){:}}_\Xi$ for the exchange term. This proves \eqref{ph}.
\end{proof}

Finally, we estimate the shifts that appear in \eqref{ph}. The one-particle operators in $\Omega_B$ and $\Omega_B^X$ have norm $O(1)$ by Newton's theorem and preserve angular momentum. Their coefficients $v$ between core and virtual orbitals satisfy
\begin{equation}\label{omega}
 \sum |v|^2/\Delta_{\max}\lle s/n\ \text{ for }\Omega_B,\qquad \sum |v|^2/\Delta_{\max}\lle s/n^3\ \text{ for }\Omega_B^X.
\end{equation}
Here $\Delta_{\max}\geq cZ/n$. For $\Omega_B$ Bessel's inequality gives $O(1)$ for each core orbital, and there are $O(n^3w)$ core orbitals with $\Delta_q\leq Zw$, $h\leq w\leq1$. For $\Omega_B^X$ the squared Hilbert--Schmidt norm is at most $(\dim B)^{-2}\iint\rho_B(x)\rho_B(y)|x-y|^{-2}dx\,dy\lle1$ by \eqref{double}. We estimate the pair creation terms as in \eqref{src2} and get
\begin{equation}\label{Obound}
 |\ip{\Omega_B}_\Xi|+|\ip{\Omega_B^X}_\Xi|\lle d_0K_*/g_*+\sqrt{sK_*/n}\lle\bar s .
\end{equation}

\section{An isolated open subshell}\label{sec:gap}
In this section we compute $D(N,Z)$ when a single subshell is partly filled. Throughout, $\cA=A$, $\vartheta=t/g$ and $1\leq t<g$, except in Proposition~\ref{P:few}, and $n_A=n_\cA$. We denote the minimum of $\Hh$ at $|\cC|+i$ electrons by $\mathcal E_i$, the expectation in a normalised ground state $\Psi_i$ by $\ip\cdot_i$, and $\ip{N_A}_i$ by $\bar N_i$. The existence of $\Psi_i$ is part of Lemma~\ref{L:dec}. Let $W_A(i)$ be the minimum of $W$ on $i$ active electrons.

We first rewrite the repulsion $W$. On $A$ the operators $\rho_A*|x|^{-1}$ and $X_A$ are equal to the numbers $gF^0$ and $V$, by the addition theorem and the integral of three spherical harmonics. The average of $n_A$ over rotations and spin is $(N_A/g)\rho_A$. Hence the operator $w_A=(n_A,n_A)-F^0N_A^2$ is equal to $(n_A-(N_A/g)\rho_A,n_A-(N_A/g)\rho_A)$, and
\begin{equation}\label{w}
 2W=w_A+F^0N_A^2-VN_A,\qquad w_A\geq0 .
\end{equation}
Let $w_A(i)$ be the minimum of $w_A$ on $i$ electrons. To bound it from above, we average over determinants. A pair of basis orbitals belongs to a random set of $i$ basis orbitals with probability $i(i-1)/g(g-1)$, and the full subshell has $w_A=0$. Averaging $W$ over the determinants of $i$ basis orbitals therefore gives $w_A(i)\leq(V-F^0)i(g-i)/(g-1)\leq Cg$, where $V\leq C$ by Section~\ref{sec:const}.

The next lemma says that the ground state is close to a product of a state of the active electrons with the ground state $\Xi$ of the core.

\begin{lemma}\label{L:dec}
Let $i\in\{t-1,t,t+1\}$. Then $\mathcal E_i$ is attained. Write $\Psi_i=\Upsilon+\Phi$ with $\Upsilon=\chi\otimes\Xi=P\Psi_i$. Then $b_\Upsilon^2\leq Cg$ and $\nm\Phi_K^2+b_\Phi^2+|\mathcal E_i-\mathcal E_i^+|\lle B_*:=d_0g+\theta_*^2$, where $\mathcal E_i^+$ is the sum of $W_A(i)$, $E_\cC$ and the values of $\lambda_\cA$ and \eqref{ph} at $N_A=i$.
\end{lemma}
\begin{proof}
The upper bound is easy: the tensor product of $\Xi$ with a state that attains $W_A(i)$ gives $\mathcal E_i\leq\mathcal E_i^+$.

For the lower bound, let $\Psi=\Upsilon+\Phi$ be any normalised vector with $|\cC|+i$ electrons, where $\Upsilon=\chi\otimes\Xi=P\Psi$. Since $Q\Xi=0$, $\chi$ has $i$ electrons. Let $\omega_\chi=\ip{w_A-w_A(i)}_\chi\geq0$. By \eqref{w}, $b_\Upsilon^2\leq\omega_\chi+Cg$. On $\Phi$ we have $N_A=i-Q$, so $b_\Phi^2=\ip{w_A+F^0(N_A-t)^2}_\Phi\leq\ip{w_A}_\Phi+o(\nm\Phi_K^2)$ by \eqref{tools}. If $N_A$ changes from $i$ to $i-Q$, then the polynomial in $N_A$ in $W-tF^0N_A$ decreases by at most $C|Q|$. Thus Lemmas~\ref{L:core} and~\ref{L:cpl} give
\[
 \ip\Hh_\Psi-\mathcal E_i^+
 \geq \omega_\chi/2+c(\nm\Phi_K^2+b_\Phi^2)-2|\ip{\Phi,H'\Upsilon}|,
\]
since $w_A(i)\nm\Phi^2$ and the expectation of \eqref{ph} multiplied by $\nm\Phi^2$ are $\lle g\bar s\nm\Phi^2\ll\nm\Phi_K^2$.

The last matrix element is $\lle\sqrt{B_*(1+\omega_\chi/g)}\,\nm\Phi_K$. Here
$B_*/g=\bar s/n+\bar s^2(1/n^2+s/g^2)\ll1$, both for $g\asymp n$ and for $s\leq n^{-\eps}$. By Young's inequality the right side is at least $c(\omega_\chi+\nm\Phi_K^2+b_\Phi^2)-O_*(B_*)$. If $P\Psi=0$, this is at least $c\Delta$. As $P$ has finite rank on this sector, $\mathcal E_i$ is attained by the min--max principle. For $\Psi=\Psi_i$ the left side is $\mathcal E_i-\mathcal E_i^+\leq0$, and the lemma follows.
\end{proof}

\subsection{Adding and removing an electron}
Lemma~\ref{L:dec} determines $\mathcal E_i$ only up to an error of order $B_*$, which is too large when $g\asymp n$. To obtain the second difference with an error $o(1)$, we use the ground state with one number of electrons to construct trial states for the next. With sums over an orthonormal basis of $A$ let
\[
 S_i^-=-\sum_f\ip{a_f^*[\Hh,a_f]}_i,\qquad
 S_i^+=\sum_f\ip{a_f[\Hh,a_f^*]}_i .
\]
The squared norms of the vectors $a_f\Psi_i$ add up to $\bar N_i$ and their energies to $\bar N_i\mathcal E_i-S_i^-$. For $a_f^*\Psi_i$ the sums are $g-\bar N_i$ and $(g-\bar N_i)\mathcal E_i+S_i^+$. Hence
\begin{equation}\label{trial}
 \mathcal E_i-\mathcal E_{i-1}\geq S_i^-/\bar N_i,\qquad
 \mathcal E_{i+1}-\mathcal E_i\leq S_i^+/(g-\bar N_i)
\end{equation}
if the denominators are positive.

As a model case, suppose that $\Hh$ is replaced by $W$. Then $\bar N_i=i$ and $S_i^-=2W_A(i)\geq F^0i^2-Vi$, and $S_i^-+S_i^+=(gF^0-V)i$ by contraction of one pair, so that $S_i^+\leq F^0i(g-i)$. We use the first inequality in \eqref{trial} at $t+1$ and the second at $t-1$ for a lower bound, and both at $t$ for an upper bound. This gives
\begin{equation}\label{EA}
 2F^0-V\leq W_A(t+1)+W_A(t-1)-2W_A(t)\leq V\qquad(1\leq t\leq g-1).
\end{equation}
The next proposition shows that the full Hamiltonian satisfies the same bounds up to small errors.

\begin{proposition}\label{P:iso}
If $g\geq n^{99/100}$ and $1\leq t<g$, then
\[
 2F^0-V-\eps'\leq D(N,Z)/\J\leq V+\eps',\qquad
 \eps'\lle\bar s/\min(t,g-t)+\bar s/\sqrt n .
\]
\end{proposition}
\begin{proof}
We have $B_*\leq C\bar s$, so by Lemma~\ref{L:dec}, $k_\Phi^2+b_\Phi^2=O_*(\bar s)$ and $\nm\Phi^2+\ip\Nh_\Phi=O_*(\bar s^2/ng)$. Thus $\bar N_i=i-\ip Q_\Phi=i+O_*(\bar s^2/ng)$. By Lemma~\ref{L:cpl} the expectation of each term of $H'$ in $\Psi_i$ differs from that in $\Upsilon$ by $O_*(\bar s)$. By \eqref{src} this is also true for the terms with $M$ or $M^*$ if $\bar n$ is replaced by $n_A$ or $\vartheta\rho_A$.

\textit{The shifts.} Write $\Omega=\Omega_A$, $\Omega^X=\Omega_A^X$. We claim that
\begin{equation}\label{O}
 \ip\Omega_i-\ip\Omega_\Xi=O_*(\bar s/\sqrt n),\qquad
 \ip{\Omega^X}_i-\ip{\Omega^X}_\Xi=O_*(\bar s/g).
\end{equation}
For the parts that preserve $\Nh$ the differences are at most
$C(\ip\Nh_\Phi^{1/2}\ip\Nh_\Xi^{1/2}+\ip\Nh_\Phi+\nm\Phi^2\ip\Nh_\Xi)$ with $\ip\Nh_\Xi\lle d_0 K_*/g$. By \eqref{omega} the pair creation terms contribute at most
$O_*((\sqrt{\bar s}+\sqrt{K_*}u_\Phi)\sqrt{s/n})$
for $\Omega$ and $1/n$ times this for $\Omega^X$. For regular pairs $g\asymp n$ and $K_*\leq Cn\bar s$, and otherwise $K_*\leq Cn$ and $\bar s=1$. This gives \eqref{O}.

\textit{The sum of $S_i^-$ and $S_i^+$.} Let $v_i=-tF^0+\ip\Omega_i-\ip{\Omega^X}_i$. Since $\ip{[\Hh,N_A]}_i=0$, the canonical anticommutation relations give, as in the sum rule of \cite{Bar},
\[
 S_i^-+S_i^+=\sum_f\ip{\{a_f,[\Hh,a_f^*]\}}_i
 =gv_i+(gF^0-V)\bar N_i+O_*(\bar s).
\]
Here $-tF^0$ comes from $\lambda_\cA$. Contraction of one active pair in the interaction gives the trace over $A$ of the direct and exchange terms, that is, the second quantisation of $\rho_A*|x|^{-1}-X_A$. Its active part is $(gF^0-V)N_A$ and its inactive part is $g(\Omega-\Omega^X)$. The part between active and inactive orbitals has expectation zero in $\Upsilon$, and is $O_*(\bar s)$ by \eqref{src}.

\textit{The bounds for $S_i^-$ and $S_i^+$.} In $S_i^-$ each normally ordered monomial is multiplied by the number of its active creators. By \eqref{w} and $\ip{N_A^2}_i\geq\bar N_i^2$, the contribution of $W$ is at least $F^0\bar N_i^2-V\bar N_i$. The contribution of $(\bar n,R)$ is $\ip{(n_A,R)}_i=t\ip\Omega_i+\ip{(\bar n,R)}_i=t\ip\Omega_i+O_*(\bar s)$, since the expectation of $(\bar n,R)$ in $\Upsilon$ is $(i-t)\nm\chi^2\ip\Omega_\Xi$. Among the other terms of $H'$ only the exchange term contributes in $\Upsilon$, and it gives $-i\nm\chi^2\ip{\Omega^X}_\Xi$ by \eqref{ph}. Together with \eqref{O} we obtain
$S_i^-\geq \bar N_i(v_i+F^0\bar N_i-V)-O_*(\bar s)$,
and hence $S_i^+\leq(g-\bar N_i)(v_i+F^0\bar N_i)+O_*(\bar s)$.

\textit{Conclusion.} We insert these bounds in \eqref{trial} as in the proof of \eqref{EA}. The four denominators are at least $\min(t,g-t)/2$. The upper bound is $V+O_*(\bar s/\min(t,g-t))$. The lower bound is $v_{t+1}-v_{t-1}+F^0(\bar N_{t+1}-\bar N_{t-1})-V-O_*(\bar s/\min(t,g-t))$, where $\bar N_{t+1}-\bar N_{t-1}=2+O_*(\bar s^2/ng)$ and $v_{t+1}-v_{t-1}=O_*(\bar s/\sqrt n)$ by \eqref{O}. This proves the proposition.
\end{proof}

\subsection{Few active electrons}
The error in Proposition~\ref{P:iso} is not small when the subshell is almost empty or almost full. For this case we use a different argument, which will also be the starting point for the counterexamples. It shows that a small number of active electrons behave as if the core were absent, except for a shift of their energies.

\begin{proposition}\label{P:few}
Suppose that $s\leq C$, $g\geq n^{99/100}$, $\vartheta=0$ and $0\leq m\leq n^{1/32}$. In the setting of Section~\ref{sec:red} suppose also that the negative $\bar\lambda_B$ are $O(n)$ and that their subshells have at most $m$ orbitals altogether. The minimum of $\Hh$ for $|\cC|+m$ electrons is
\[
 \sigma_0+\min_\chi\ip{\lambda_\cA+W+\sum_B\alpha_B N_B}_\chi+O(n^{-c}),
 \qquad\alpha_B=\ip{\Omega_B-\Omega_B^X}_\Xi ,
\]
where $\chi$ ranges over the unit states of $m$ active electrons and $\sigma_0$ is independent of $m$. If $\cA=A$ and the field of the minimiser with $|\cC|+g$ electrons is used, then the minimum for $|\cC|+g-m$ electrons is $W_A(g-m)$ plus an affine function of $m$ and $O(n^{-c})$.
\end{proposition}
\begin{proof}
Here $\Delta\gge n^{1.99}$.

\textit{The repulsion of the active electrons.} Let $f\in\cA$ be a unit vector. Since $|f|^2\leq\rho_\cA$, the potential of $|f|^2$ is at most $\sup(\rho_\cA*|x|^{-2})^{1/2}\lle n^{3/4}$. The same bound holds for the density of one electron in a state of several active electrons when the coordinates of the others are fixed. By \eqref{double} and $\int|\gamma_\cA(x,y)|^2dy=\rho_\cA(x)$, the Cauchy--Schwarz inequality gives $\ip{X_\cA}_f\lle\sqrt n$. Thus $(n_{\cA},n_{\cA})=2W+\dG(X_\cA)\lle n^{3/4}N_{\cA}^2$. Consequently $b_\Upsilon^2\lle n^{13/16}$ for $\Upsilon=\chi\otimes\Xi$. If $P\Phi=0$, then $N_{\cA}=m-Q$ on $\Phi$ and $b_\Phi^2\ll\nm\Phi_K^2$ by \eqref{tools}.

\textit{Reduction to the range of $P$.} Let $\lambda_0$ be the sum of the negative $\bar\lambda_B$ with multiplicities, and let $L_0=\lambda_\cA-\lambda_0$ and $K_0=H_\cC-E_\cC+L_0$. Then $L_0\geq0$, and the minimum zero is attained for $m$ electrons since $\bar\lambda_A=0$. Let $\mathcal E$ be the infimum of $\Hh$ for $|\cC|+m$ electrons. Product states and Lemmas~\ref{L:core} and~\ref{L:cpl} show that $\mathcal E=E_\cC+\lambda_0+O(n^{7/8})$, and that $\Hh-\mathcal E=(1+O(n^{-c}))K_0$ on the range of $1-P$ in the sense of forms. In particular $\Hh-\mathcal E$ is positive there. Since $P$ has finite rank, $\mathcal E$ is attained by a vector with $P\Psi\neq0$. We now minimise the form of $\Hh-\mathcal E$ at $\Upsilon+\Phi$ over $\Phi$ by completing the square, and get
\[
 \mathcal E=\min_\chi\{\ip{\Hh}_\Upsilon-(1+O(n^{-c}))
 \nm{K_0^{-1/2}(1-P)H'\Upsilon}^2\}.
\]
Here the norm is the supremum of $|\ip{\Phi,H'\Upsilon}|$ over $P\Phi=0$ and $\ip{K_0}_\Phi\leq1$. By Lemma~\ref{L:cpl} it is $\lle1$, and all terms of $H'$ except those in \eqref{src} contribute $\ll1$, since $\theta_*^2\lle n^{-0.49}$.

\textit{Terms with active annihilators.} Among the operators in \eqref{src} those that contain an active annihilator contribute $\ll1$ as well. Suppose first that there is one active annihilator and no active creator. In an orthonormal basis of natural orbitals $f$ of $\chi$ the vectors $a_f\chi$ are orthogonal, and their squared norms $p_f$ add up to $m$. In the proof of \eqref{src} we may replace $\rho_\cA$ by $\sum_fp_f|f|^2$. By \eqref{double} and \eqref{mix} the square of the norm is then $\lle m/n$.

Next consider the terms with one active creator $a_j^*$, one active annihilator $a_f$ and creators $a_q^*,a_r^*$ of excitations, with coefficients $v_{qrjf}$. We move the creator with the larger $\Delta_q$ to the left. For fixed $f$ and $q$ we use $\nm{\sum_rv_{qrjf}a_r^*}^2\leq\sum_r|v_{qrjf}|^2$, and the operators $a_j^*$ with fixed $f$ and $q$ contribute a factor $m$, since $\sum_ja_j^*a_j=N_\cA$. Bessel's inequality in $q$ and $r$ and \eqref{double} give for the square of the norm
\[
 \frac{Cm}\Delta\sum_{q,r,j,f}p_f|v_{qrjf}|^2
 \lle \frac m\Delta\sum_f p_f\int\frac{|f|^2}r\int\frac{\rho_\cA}r
 \lle \frac{m^2g_*}\Delta\lle\frac{m^2}n .
\]
For two active annihilators the square is at most $C\Delta^{-1}\iint\nm{a(y)a(x)\chi}^2|x-y|^{-2}dx\,dy\leq C\Delta^{-1}m\nm{\rho_\cA*|x|^{-2}}_\infty\lle m\hat n/\Delta$. Thus only the sum $\mathcal Y$ of the terms that consist of creators remains. It creates one or two active electrons, with $Q=-1$ and $Q=-2$ respectively.

\textit{Terms that consist of creators.} These terms are not small, but we will see that their contribution is almost independent of $\chi$. Let $K'=H_\cC-E_\cC+\lambda_\cA$ and $\Psi_0=K'^{-1/2}\mathcal Y(|0\rangle\otimes\Xi)$, where $|0\rangle$ is the active vacuum. For $Q=-1,-2$ and at most two active electrons $K'\geq c(K+\Delta)$, so $\nm{\Psi_0}\lle1$. Let $\hat\chi$ denote exterior multiplication by $\chi$. Its norm is at most $(m+2)\nm\chi$ on states of at most two active electrons, and it commutes with $\mathcal Y$. We claim that $K_0^{-1/2}\mathcal Y\Upsilon=\hat\chi\Psi_0+O(n^{-c})$ if $\ip{L_0}_\chi\leq Cn^{7/8}$.

For $\tau>0$ we have $\exp(-\tau K_0)\hat\chi=\hat\chi_\tau\exp(-\tau K')$ with $\chi_\tau=\exp(-\tau L_0)\chi$, because $\lambda_\cA$ is a sum of one-electron operators. We use the formula $K_0^{-1/2}=\int_0^\infty\exp(-\tau K_0)\,d\tau/\sqrt{\pi\tau}$. The error in the claim is at most
\[
 C(m+2)\sqrt{\ip{L_0}_\chi}\,\nm{\Psi_0}\int_0^\infty\tau^{-1/2}\exp(-c\Delta\tau)\,d\tau\lle n^{1/32+7/16}\Delta^{-1/2},
\]
since $\nm{\chi-\chi_\tau}^2\leq\tau\ip{L_0}_\chi$ and $\nm{\sqrt{K'}\exp(-\tau K')}\leq C\tau^{-1/2}\exp(-c\Delta\tau)$. The hypothesis on $\ip{L_0}_\chi$ is satisfied by the minimisers in the last formula for $\mathcal E$ and in the proposition, since $W\geq0$ and since product states bound both minima from above.

It remains to compute the norm of $\hat\chi\Psi_0$. Let $\gamma^{(1)}$ and $\gamma^{(2)}$ be the active one- and two-electron density matrices of $\Psi_0$, where $\gamma^{(2)}$ counts unordered pairs. The canonical anticommutation relations give
\[
 \nm{\hat\chi\Psi_0}^2=\nm{\Psi_0}^2-\ip{\dG(\gamma^{(1)})}_\chi+
 \Big\langle\sum_{i<j}\gamma^{(2)}_{ij}\Big\rangle_\chi .
\]
We show that the last two terms are small. By invariance under rotations and spin $\gamma^{(1)}$ is a multiple of the identity on each active subshell. If one created orbital is fixed, then the factor $g_*$ in the square of \eqref{src} is replaced by $1$, by \eqref{double} and \eqref{mix}, and so $\nm{\gamma^{(1)}}\lle1/n$. To bound $\gamma^{(2)}$ let $\xi$ be a unit vector for two active electrons. Contraction of the two active creators in $\mathcal Y$ with $\xi$ leaves two creators of holes. By Bessel's inequality the sum of their squared coefficients is at most $C\iint|\xi(x,y)|^2|x-y|^{-2}dx\,dy\lle\hat n$, and since $\ip\Nh_\Xi\leq1$ they give a vector of norm $\lle\sqrt{\hat n}$ when applied to $\Xi$. In the integral for $K'^{-1/2}$ the pair $\xi$ is replaced by $\exp(-\tau\lambda_\cA)\xi$, of norm at most $\exp(Cn\tau)$, while the core gives the factor $\exp(-c\Delta\tau)$. Thus $\nm{\gamma^{(2)}}\lle\hat n/\Delta$. The last two terms are therefore $\lle m/n+m^2\hat n/\Delta\ll1$. This proves the first assertion with $\sigma_0=E_\cC-\nm{\Psi_0}^2$.

\textit{Few holes.} For the second assertion we use normal order relative to $\cC\cup A$ and keep $A$ active. The exchange operator is now $X_\cC+X_A$, and it satisfies the bounds of Lemma~\ref{L:in}. With $a_h=a^*$ we have $M=-(a_h^*d+pa_h)$, and the fluctuation of the active density is $-a_h^*a_h$. Let $N_h$ be the number of active holes, so that $N_h-Q=m$. In the estimates of $H'$ the fields $p$ and $d$ exchange their roles, the contraction in $M^*M$ now acts on core holes, and in the proof of \eqref{src} we choose $\phi_4$ as before. The terms that consist of creators have $Q=1$ or $Q=2$. The active one-particle operator is scalar by invariance under rotations and spin, and so is \eqref{ph}. If $W_h$ is the repulsion of the active holes, then \eqref{w} gives $W=(gF^0-V)(g/2-N_h)+W_h$. The terms other than $W_h$ are affine in $m$ on the range of $P$. This proves the second assertion.
\end{proof}

\subsection{Proof of Theorems \ref{T1}--\ref{T3}}
We can now prove the first three theorems. We begin with Theorem~\ref{T1}, where $s\leq n^{-\eps}$ for large $N$, after a decrease of $\eps$. Distinct shells near the Fermi level are separated by at least $cZ/n$ in units of $\J$, and by Lemma~\ref{L:ang} the subshells of the shell $m$ are filled below and empty above $L$.

Let $1\leq t<g$. If $g<n^{99/100}$, then $B_*\ll1$, and the theorem follows from Lemma~\ref{L:dec} and \eqref{EA}. Let $g\geq n^{99/100}$. If $\min(t,g-t)\geq n^{1/32}/2$, we use Proposition~\ref{P:iso}. Otherwise we use Proposition~\ref{P:few} and \eqref{EA}, with the field for $|\cC|$ or for $|\cC|+g$ electrons at all three electron numbers. In each case the affine terms cancel in $D/\J$. By Section~\ref{sec:const} the numbers $F^0$ and $V$ differ from those of the hydrogenic subshell by $o(1)$.

Now let $t=0$, so that all subshells are closed. We use Section~\ref{sec:mb} without active orbitals. Let $\lambda_+$ be the lowest virtual and $\lambda_-$ the highest core level, and let their mean take the place of $\lambda_A$, so that $2\Delta=\lambda_+-\lambda_-$. If $L>0$, then these levels belong to $(m,L)$ and $(m,L-1)$, and $2\Delta\geq cnL$ by Lemmas~\ref{L:ang} and~\ref{L:in}. Below $cZ/n$ the core orbitals have $l<L$ and $L(L-1)-l(l+1)\leq C\Lambda/n$, and as $\Lambda\geq cnL$ the estimates of Lemma~\ref{L:in} hold with $g_*=L$. If $L=0$, then there are no $\Delta_q$ below $cZ/n$, the estimates hold with $g_*=1$, and $2\Delta=(1+o(1))Z/n$ since $\beta=o(h)$.

For $Q=\pm1$ Lemma~\ref{L:core} and the states with one excitation show that the minimum of $H_\cC$ is between $(1-n^{-c})\Delta$ and $\Delta$. For $Q=0$ it is between $-o(\Delta)$ and $0$. Hence $D(N,Z)/\J=(2+o(1))\Delta$, which proves the theorem for $t=0$.

For Theorems~\ref{T2} and~\ref{T3} we use regular pairs, for which Proposition~\ref{P:iso} gives an error $\ll1$. We apply Proposition~\ref{P:reg} with an arbitrarily small exceptional fraction, and then with $z_0=0.99928$. By Lemma~\ref{L:FV}, $2F^0-V>0.033$ for $L/j\leq z_0$ and large $n$, and $1-z_0^2<0.0015$. This proves Theorems~\ref{T2} and~\ref{T3}. The remark after Theorem~\ref{T1} follows from that theorem in the same way, since the hydrogenic subshells with $L>z_0m$ contain a proportion $1-z_0^2+o(1)$ of the integers.

\section{The numbers $F^0$ and $V$}\label{sec:const}
In this section we compute the limits of $F^0$ and $V$ and show that $2F^0-V$ is positive unless $L/j$ is very close to $1$. Let $n\to\infty$, $j/n\to1$ and $L/j\to z<1$. Let $e=\sqrt{1-z^2}$ and $r=1+e\cos\Theta$, where $\Theta$ is uniform on $(0,\pi)$, let $r'=1+e\cos\Theta'$ with an independent $\Theta'$ of the same law, and let $\xi=r_</r_>$. For fixed $k$, Lemma~\ref{L:kep} gives
$F^k\to\E(r_<\xi^k)$, since the orbit averages contain the weights $r$ and $r'$, and since the kernel is at most $(rr')^{-1/2}$ and $\ip{1/r}\leq C$.

To pass to the limit in the sum that defines $V$, we need a bound that is uniform in $k$. If $L$ is large, then Young's inequality and Lemma~\ref{L:amp} with $\widetilde U(y)=\exp(y/2)U(\exp y)^2$ give
\[
 F^k=\int\widetilde U(y)\bigl(\widetilde U*\exp(-(k+1/2)|\cdot|)\bigr)(y)\,dy
 \leq C\nm{\widetilde U}_{4/3}^2/\sqrt{k+1}\leq C_z/\sqrt{k+1}.
\]

We also need the coefficients of the sum. Let $p_i=|P_{2i}(0)|=4^{-i}\binom{2i}i$. By the factorial formula and the orthogonality of the $3j$-symbols,
\[
 V=\sum_{i=0}^Lc_{L,i}F^{2i},\quad c_{L,i}=\frac{(2L+1)p_{L-i}p_i^2}{(2L+2i+1)p_{L+i}},
 \quad \sum_i(4i+1)c_{L,i}=2L+1 .
\]
Wallis' product gives $\pi(i+1/4)<p_i^{-2}<\pi(i+1/2)$. Hence for $1\leq i\leq L/2$
\[
 (c_{L,i}/p_i^2)^2\leq\frac{(L+1/2)^2}{(L+i+1/2)(L-i+1/4)}\leq\frac{2(2L+1)}{3L+1}\leq\frac{36}{25},
\]
because the denominator decreases in $i$. The sum rule gives $\sum_{i>L/2}c_{L,i}\leq1$. Thus the indices $i>k_0$ contribute $O_z(k_0^{-1/2})$ to $V$, uniformly in $L$. For $L\to\infty$ it follows that $V\to\E(r_<\sum_{i\geq0}p_i^2\xi^{2i})$, and for fixed $L$ the sum is finite. In particular $V$ is bounded, and the values of $F^0$ and $V$ in the field and for the hydrogenic subshell differ by $o(1)$.

\begin{lemma}\label{L:FV}
The limit of $F^0$ is $1-4\sqrt{1-z^2}/\pi^2$. All limits of $2F^0-V$ are greater than $0.080$ if $z\leq0.999$, and greater than $0.033$ if $z\leq0.99928$.
\end{lemma}
\begin{proof}
We first compute the limit of $F^0$. Let $v=4e/\pi^2$ and $\varrho=|\cos\Theta-\cos\Theta'|$. Extending the angles to a full period and passing to their half sum and half difference, we see that $\varrho$ has the law of $2\sin\Theta\sin\Theta'$. Integration gives $\E\varrho=8/\pi^2$, $\E\log\varrho=-\log2$ and $\E(\varrho\log\varrho)=(8/\pi^2)(3\log2-2)$. Since $r_<=(r+r'-e\varrho)/2$, the limit of $F^0$ is $\E r_<=1-v$.

Next we estimate $V/F^0$. Let $\E_0$ be the expectation with weight $r_</(1-v)$. Then $\E_0r_>=1/(1-v)$, and $\E_0 \xi\geq(1-v)/(1+v)=:\xi_0$ by the Cauchy--Schwarz inequality. Replacing $\Theta,\Theta'$ by $\pi-\Theta,\pi-\Theta'$, we see that $\E(r_<|\varrho)=1-e\varrho/2$, and so $-\E_0\log\varrho=(\log2+(3\log2-2)v)/(1-v)$. Let $q_i=1/i-\pi p_i^2>0$. For $L\to\infty$ we use $1-\xi^2=e\varrho(1+\xi)/r_>$, $\log(1+\xi)\geq\xi\log2$ and Jensen's inequality, and obtain
\begin{align*}
 \pi\lim(V/F^0-1)&\leq\E_0\Big[-\log(1-\xi^2)-\sum_{i=1}^4q_i \xi^{2i}\Big]\\
 &\leq-\E_0\log\varrho-\log(e(1-v))-\xi_0\log2-\sum_{i=1}^4 q_i \xi_0^{2i}=:f(v).
\end{align*}
We now show that the resulting lower bound for $2F^0-V$ can be checked at a few points. The second derivative of $\xi_0^k$ in $v$ is at most $4k^2/(1+v)^3$, and $4i^2q_i<1$ for $i\leq4$. Therefore
$(1+v)^3f''\geq(1+v)^3/v^2+1+2(4\log2-2)-4\log2-16>0$ for $0<v\leq0.41$. Hence $(1-v)(1-f/\pi)$ is logarithmically concave where it is positive, and on an interval it is at least the minimum of its values at the endpoints. Its values for $e=1$, $0.0447$ and $0.03794$ are greater than $0.328$, $0.081$ and $0.0339$. This proves the two bounds, since $\sqrt{1-0.999^2}>0.0447$ and $\sqrt{1-0.99928^2}>0.03794$.

It remains to consider fixed $L$, where $e=1$. With $r_>=2y$ and $r_<=2y\xi$ the expectation becomes the integral of $4\pi^{-2}\xi^{k+1/2}y/\sqrt{(1-y)(1-\xi y)}$ over the unit square. The substitution $1-y=y'^2$ in the inner integral gives for $k\geq1$
\[
 \pi^2\lim F^k=4\int_0^1[\xi^{k-1}(1+\xi)\operatorname{arctanh}\sqrt \xi-\xi^{k-1/2}]d\xi
 =\frac8{k(k+1)}\sum_{i=0}^{k-1}\frac{k-i}{2i+1},
\]
where the last step uses the power series of $\operatorname{arctanh}$. Thus the limits of $F^k/F^0$ for $k=2$ and $k=6$ are below $0.531$ and $0.299$. For $L\leq3$ we use $\sum_{i>0}c_{L,i}\leq2L/5$. For $L\geq4$ the terms with $1\leq i\leq L/2$ contribute at most $1.2f(4/\pi^2)/\pi<1.2\cdot0.448$ to $\lim V/F^0$, and in the other terms $F^{2i}\leq F^6$. In both cases $\lim V/F^0\leq1+1.2\cdot0.448+0.299<1.84$, so that $\lim(2F^0-V)>0.16\,(1-4/\pi^2)>0.080$.
\end{proof}

\section{Averages over the number of electrons}\label{sec:mean}
In this section we prove Theorem~\ref{T4}. The idea is that a second difference over a distance $k$ comparable to $\min(N,Z-N)$ can be read off from the leading term of the energy, and this leading term is strictly convex. Which asymptotic formula applies depends on the limit of $N/Z$.

\begin{proof}[Proof of Theorem~\ref{T4}]
The identity follows by summation by parts. If the first assertion were false, there would be a sequence of exceptions with $\min(N,Z-N)\to\infty$ along which $N/Z$ converges. We therefore consider any sequence with $N\to\infty$, $Z-N\to\infty$ and $N/Z\to p$, in atomic units, and distinguish three cases.

\textit{The case $p=0$.} Let $n$ be as in Section~\ref{sec:results}. Filling the hydrogenic shells gives the energy $-Z^2(n+O(1))$ without repulsion. The density of a minimising determinant is bounded by that of the complete shells through the last occupied one, whose potential is at most $CZn$, since the hydrogenic mean of $1/r$ is $Z/j^2$. Thus the repulsion is $O(ZnN)=o(Z^2n)$. Since $-x^{1/3}$ is strictly convex, the sum in the theorem is positive for large $N$.

\textit{The case $0<p<1$.} The three ratios of electron number to charge tend to $p$ and $p\pm\alpha\min(p,1-p)$, which lie in $(0,1)$. By \cite[Theorem III.1, Remark 1, and Theorem II.32(i)]{LS} for one nucleus and two spin states, the energies divided by $Z^{7/3}$ tend to the Thomas--Fermi energies of unit charge at these ratios, which are a strictly convex function of the ratio. So the sum is again positive.

\textit{The case $p=1$.} Let $\sigma=Z-N$, so that $\sigma\to\infty$ and $\sigma/Z\to0$. By \cite[Theorem~1.1]{AI}, $E(Z-\sigma,Z)-E(Z,Z)=(c_{\rm TF}+o(1))\sigma^{7/3}$, where $c_{\rm TF}$ is the corresponding coefficient in Thomas--Fermi theory. A weaker form was conjectured in \cite{Sol}. We apply this also to $\sigma\pm k$ and get the second assertion of the theorem with $c(\alpha)=c_{\rm TF}((1+\alpha)^{7/3}+(1-\alpha)^{7/3}-2)/\alpha^2>0$. This also completes the proof of the first assertion. Clearly $c(\alpha)\to28c_{\rm TF}/9$ as $\alpha\to0$.

\textit{The value of $c_{\rm TF}$.} It remains to compute this constant. We use \cite[Theorems II.10, II.14 and II.17]{LS} for one nucleus of charge $Z$ and $Z-\sigma$ electrons, in our units. The minimising density has a finite radius $R$. Inside it the screened potential minus $\sigma/R$ is a function $\phi$ with $\nabla^2\phi=4(2\phi)^{3/2}/3\pi$, $\phi(R)=0$, $\phi'(R)=-\sigma/R^2$ and $r\phi\to Z$ as $r\to0$. We introduce $c_0=81\pi^2/8$, $\lambda=ZR^3/c_0$, $\xi=r/R$ and $y_\lambda=r^4\phi/c_0$. With primes for derivatives in $\log\xi$ we have
$y''-7y'+12y=12y^{3/2}$, $y(1)=0$, $-y'(1)=\sigma R^3/c_0$ and $y/\xi^3\to\lambda$ as $\xi\to0$.

We first show that $\sigma/Z\to0$ implies $\lambda\to\infty$. The function $f=\xi^{-3}y_\lambda$ solves $f_{\xi\xi}=12 f^{3/2}/\sqrt \xi$ with boundary values $\lambda$ and $0$. By comparison $f$ increases with $\lambda$, and $f/\lambda$ decreases, since it solves the same equation with the coefficient $12\sqrt\lambda$. Hence $\sigma/Z=-f_\xi(1)/\lambda$ decreases in $\lambda$ and is positive, and $\sigma/Z\to0$ implies $\lambda\to\infty$.

Next we identify the limit of $y_\lambda$. At a maximum of $y_\lambda$ the equation gives $y_\lambda\leq1$. Therefore $y_\lambda$ increases to a limit $y$ with $0<y\leq1$ on $(0,1)$, which solves the same equation, and the derivatives converge locally uniformly on $(0,1]$. For $0<t<1$ comparison gives $y_\lambda(t\xi)\geq y_{\lambda t^3}(\xi)$, so $y$ is decreasing in $\xi$. Its limit at $\xi=0$ is a positive constant solution of the equation, hence equal to $1$, and $y'\to0$ there. At a zero of $y'$ in the interior we would have $y''=12(y^{3/2}-y)<0$, which contradicts the monotonicity. So $y'<0$ on $(0,1)$.

This allows us to reduce the order of the equation. Let $w=1-y$, and regard $v=w'$ as a function of $w\in(0,1)$. Then $v>0$, $v(0)=0$ and
\[
 \frac{dv}{dw}=7+12\,\frac wv\,\psi(w),\qquad \psi(w)=\frac{1-w}{1+\sqrt{1-w}},\qquad\int_0^1\psi\,dw=\frac53-2\log2 .
\]
Since $0\leq\psi\leq1/2$, we have $7\leq v/w\leq7+6/7<8$. Since $\psi$ is decreasing and $v\leq8w$, we get $v/w\geq a:=7+\frac32(\frac53-2\log2)$, and hence $a\leq v(1)\leq7+12(\frac53-2\log2)/a$.

Finally, for $0<\sigma'\leq\sigma$ let $R(\sigma')$ be the radius for $Z-\sigma'$ electrons. Then $\sigma'R(\sigma')^3\to c_0v(1)$ uniformly as $\sigma/Z\to0$, because the boundary value problem depends only on $\sigma'/Z$. By \cite[Theorem II.10]{LS} the derivative of the energy with respect to $\sigma'$ is $\sigma'/R(\sigma')=(1+o(1))(c_0v(1))^{-1/3}\sigma'^{4/3}$. Integration gives $c_{\rm TF}=\frac37(c_0v(1))^{-1/3}$, and the bounds for $v(1)$ give $0.147<28c_{\rm TF}/9<0.148$.
\end{proof}

\section{Atoms for which convexity fails}
In this section we prove Theorem~\ref{T5}. We look for atoms in which a subshell $A=(n,L)$ with many orbitals and a subshell $B=(n+1,b)$ with a bounded number of orbitals have almost the same energy, as described in the introduction. The proof has three steps. We first find charges at which the two levels nearly coincide and no other level is close. Then we use Section~\ref{sec:gap} to reduce the problem to a fixed number of electrons in $A\oplus B$. Finally, we study this problem in the limit $n\to\infty$, where the electrons in $A$ behave like classical points on a sphere.

We may suppose that $S\geq1$. Let $b$ be an integer that is large depending on $S$, let $z_A$ satisfy
\begin{equation}\label{zA}
 \frac{3S+6}b<1-\sqrt{1-z_A^2}<\frac{3S+7}b,
\end{equation}
and let $s_0=1/G(z_A)$. Then $s_0\to\infty$ as $b\to\infty$. We will choose $L/n$ close to $z_A$ and $n^4/Z$ close to $s_0$, which makes the levels of $A$ and $B$ agree to leading order by \eqref{height}.

We need a generic value of $z_A$, so that no third level comes close as well. For integers $2\leq m<s_0G(1)$ let $z_m\in(0,1)$ be the solution of $G(z_m)=mG(z_A)$, and let $z_m'=mG'(z_A)/G'(z_m)$, which is the derivative of $z_m$ with respect to $z_A$. We choose $z_A$ such that $s_0G(1)$ is not an integer and that $kz_m'$ is not an integer for any integers $2\leq m<s_0G(1)$ and $1\leq k\leq s_0G(1)$. This excludes only countably many values of $z_A$. Otherwise the analytic function $z_m$ of $z_A$ would be affine for some $m$, hence equal to $\sqrt m\,z_A$ since $G(z)\sim I(0)z^2/2$ at zero, which contradicts the strict decrease of $G(z)/z^2$.

From now on $n$ is a large integer and $N=2n^3/3+O(n^2)$, and we let $\J=Z/n^2$, which changes $\J$ only by a factor $1+O(1/n)$.

\begin{lemma}\label{L:cr}
There is $\delta>0$ such that for every large $n$ there are real numbers $Z_*$ and $N_*$ and an integer $L$, with $n^4/Z_*\to s_0$ and $L/n\to z_A$ as $n\to\infty$, for which a reduced Hartree--Fock minimiser for $(N_*,Z_*)$ has the following properties. The subshell $A=(n,L)$ is empty, the Fermi level can be chosen as $\mu=E_A$, and $|Z_*E_A-Z_*E_{n+1,b}|\leq Cn$. There are $O(1)$ electrons in the shell $n+1$ and none in higher shells. All levels $E_{jl}$ except $E_A$ and $E_{n+1,l}$ with $l\leq\sqrt n$ satisfy $|Z_*E_{jl}-Z_*E_A|\geq\delta n^2$, and even $|Z_*E_{jl}-Z_*E_A|\geq\delta n^3$ if $l\geq(1-\delta)j$.
\end{lemma}
\begin{proof}
\textit{The crossing of $A$ and $(n+1,b)$.} Let $L=\lfloor nz_A\rfloor+i$ with $1\leq i\leq\lfloor s_0G(1)\rfloor$. We will find a suitable charge for each of these $i$ and show at the end that at least one $i$ has all the required properties. For $s$ near $s_0$ and $Z=n^4/s$ we consider the minimisers with $A$ empty and $\mu=E_A$. By the closedness proved in Section~\ref{sec:count} there is one for each $s$, whose electron number is the infimum of those for which $A$ can be partly occupied. By \eqref{height},
$\xi:=Z(E_{n+1,b}-E_A)=n^3(1/s-G(z_A)+o(1))$.

Since $s_0G(1)$ is not an integer, we can choose the interval of $s$ and a constant $c$ so small that all levels within $cn^3$ of $Z\mu$ belong to boundedly many shells and have $l/j$ bounded away from $1$. In each of these shells the values of $l(l+1)$ for the levels within $w\leq cn^3$ of $Z\mu$ lie in an interval of length $O(w/n)$ by \eqref{ang}, so there are at most $C(n+w/n)$ such orbitals. For two of these minimisers at the same charge \eqref{conv} gives $y\leq C|N_2-N_1|\leq Cn^2$. Only orbitals within $Cy$ of $Z\mu$ change their occupation, so $y\leq C(n+y/n)$, and hence $y=O(n)$. Therefore the values of $\xi$ at each charge lie in an interval of length $O(n)$.

The set of pairs $(Z,\xi)$ is closed, and $\xi$ has opposite signs at the two ends of the interval of $s$. Hence $|\xi|\leq Cn$ for one of the minimisers at some charge $Z_i$, since otherwise the charges with positive and with negative $\xi$ would form two disjoint nonempty closed sets that cover the interval. It follows that $n^4/Z_i\to s_0$, and \eqref{ang} and \eqref{height} give all assertions about the shells $j\geq n$.

\textit{The lower shells.} In a shell $n+1-m$ with $m\geq2$ a level can be within $o(n^3)$ of $Z_iE_A$ only if $m<s_0G(1)$ and $l/n\to z_m$. To exclude such levels, we compare the choices $i$ and $i+k$, with parameters $\beta$ and $\beta'$ and $\tau=|\log(\beta'/\beta)|$. In the second field $E_{n,L+k}-E_{n,L}\leq C\beta h$, so \eqref{resp} applies with $d=C\beta h$. By the preceding count $\mathfrak m(4w)\leq C(n+n^3w)$. This count applies because $\tau=o(1)$, and $y=o(n^3)$ since $n^{-3}\rho$ converges to $\rho_0$ for both choices. Since $Z\asymp n^4$ and $\beta\asymp h$, we obtain $y\lle n^{3/2}+n^2\sqrt\tau+n^{5/2}\tau$, and hence $y/Z_i=o(\beta h+|\beta'-\beta|)$. By integration of $\partial_\beta E=\ip u$ at fixed density and by \eqref{ang}, the difference between a fixed level with $l/n\to z$ in one of these shells and the level $E_{n,L}$ or $E_{n,L+k}$, respectively, changes by
\[
 (\beta'-\beta)(G(z)-G(z_A))-k\beta hG'(z_A)+o(\beta h+|\beta'-\beta|).
\]
For the level $(n+1,b)$ we have $z=0$, and the change is $O(n^{-3})=o(\beta h)$. Hence $\beta'-\beta=-k\beta hG'(z_A)/G(z_A)+o(\beta h)$. For $z=z_m$ the change is therefore $-(kz_m'+o(1))\beta hG'(z_m)$, where $\beta hG'(z_m)$ is the distance between consecutive levels near $z_m$ up to a factor $1+o(1)$.

Now suppose that the shell $n+1-m$ had levels within $\delta n^2$ of $Z_iE_{n,L}$ and of $Z_{i+k}E_{n,L+k}$ for the two choices. Then $kz_m'$ would differ from an integer by $O(\delta)+o(1)$. This is impossible if $\delta$ is sufficiently small, since none of the finitely many numbers $kz_m'$ is an integer. Thus each $m$ excludes at most one $i$. Since there are $\lfloor s_0G(1)\rfloor$ choices of $i$ and only $\lfloor s_0G(1)\rfloor-1$ values of $m$, at least one $i$ remains.
\end{proof}

\subsection{Reduction to finitely many electrons}\label{sec:red}
Our next goal is to replace the atom by a problem for a fixed number of electrons in $A\oplus B$. Let $\cA$ consist of $A$ and the subshells $(n+1,l)$ with $l\leq\sqrt n$, and let the core consist of the other filled subshells. We keep the orbitals and the levels $E_q$ of Lemma~\ref{L:cr} fixed. Let $\rho$ and $u$ be the corresponding density and potential, and let $\beta_*=n^3/Z_*$ and $H_u=H_0+\beta_*u$. For integers $Z$ with $|Z-Z_*|\leq C_1n^2$,
\[
 ZH_0+\rho_\cC*|x|^{-1}=ZH_u-v,\qquad
 v=(\rho-\rho_\cC)*|x|^{-1}+(Z-Z_*)\beta_*u .
\]
In Sections~\ref{sec:mb} and~\ref{sec:gap} we take $\vartheta=0$ and use $X_\cC+v$ in place of $X_\cC$ in the Hamiltonian and in $\lambda_q$. We have $|v|\leq Cn\min(1,1/r)$. Where positivity is used, we treat $X_\cC$, $\max(v,0)$ and $\max(-v,0)$ separately. The last two satisfy the bound for $X_\cC$ in Lemma~\ref{L:in}, and in the proof of \eqref{src2} the trace of $X_\cC^2$ is replaced by $\tr(\gamma_\cC v^2)\leq Cn^5$. For fixed $l$, $\ip v_{n+1,l}-\ip v_{n+1,b}=O(1)$ by \eqref{lev}, since $\rho-\rho_\cC$ has bounded charge.

\textit{Tuning the charge.} Let $B=(n+1,b)$, and let $\hat\lambda_{B'}=\bar\lambda_{B'}+\alpha_{B'}$ for the active subshells $B'$. By \eqref{ang}, Lemma~\ref{L:in} and \eqref{Obound}, the difference $\hat\lambda_{n+1,l}-\hat\lambda_B$ has the sign of $l-b$ and absolute value at least $cn$ for $l\neq b$. By \eqref{lev}, $\hat\lambda_B-\hat\lambda_A=(Z-Z_*)\beta_*(G(z_A)+o(1))+O(n)$, where the constant in the last term does not depend on $C_1$. Thus for a large constant $C_1$ this difference takes values $\geq n$ and values $\leq-n$.

We claim that if $Z$ increases by $1$, then $\hat\lambda_B-\hat\lambda_A$ changes by $o(1)$. For $\bar\lambda_B-\bar\lambda_A$ the change is $O(1/n)$. For $\alpha_A$ and $\alpha_B$ we compare the ground states $\Xi$ and $\Xi'$ at $Z$ and $Z+1$, with $\ip{\Xi,\Xi'}\geq0$. On $Q=0$ the change of $H_\cC$ is the normally ordered second quantisation of $H_u-E_A-\beta_*u$ on the inactive orbitals. In either ground state the part with $H_u-E_A$ is $\lle k_\Xi^2/Z$. The part with $\beta_*u$ is $\lle n^{-1}$ by \eqref{tools} and by the first bound in \eqref{omega}, which holds for every bounded radial function. By the variational principle at both charges $\ip{H_\cC-E_\cC}_{\Xi'}\lle n^{-1}$, so Lemma~\ref{L:core} gives $\nm{\Xi'-\ip{\Xi,\Xi'}\Xi}_K\lle n^{-1/2}$. It follows that $1-\ip{\Xi,\Xi'}\lle n^{-3}$ and that $\Phi=\Xi'-\Xi$ satisfies $\nm\Phi_K\lle n^{-1/2}$. By \eqref{omega} and \eqref{tools} the numbers $\ip{\Omega_{B'}}$ and $\ip{\Omega_{B'}^X}$ in the two states differ by $\lle n^{-1/2}(k_\Phi u_{\Xi'}+k_\Xi u_\Phi)+n^{-1}$, which is $o(1)$. This proves the claim. Hence for any bounded numbers $\hat\lambda$, which may depend on $n$, there is an integer $Z$ with $|Z-Z_*|\leq C_1n^2$ and $\hat\lambda_B-\hat\lambda_A=\hat\lambda+o(1)$.

\textit{Restriction to $A\oplus B$.} Let $m=2b^2+a_0+i$ with $i\in\{0,1,-1\}$ and a fixed integer $a_0\geq4b+4$. For this $Z$ the negative $\bar\lambda_{B'}$ are $O(n)$, and their subshells have at most $2(b+1)^2\leq m$ orbitals altogether, so Proposition~\ref{P:few} applies. Let $P_0$ be the projection onto the states of $m$ active electrons in which the subshells $(n+1,l)$ are full for $l<b$ and empty for $l>b$, and let $e_0$ be the minimum of $\sum_{B'}\hat\lambda_{B'}N_{B'}$ on these states. Then this operator is at least $e_0+cn(1-P_0)$. The determinants that fill the subshells with $l<b$ and have the remaining electrons in $A$ satisfy $\ip W\leq C$ on average over the choice of basis orbitals in $A$, since the density of a full subshell divided by its dimension has a bounded potential. Hence $\ip W_\chi\leq C$ and $\nm{(1-P_0)\chi}=O(n^{-1/2})$ for a minimiser $\chi$.

By the bound for $(n_\cA,n_\cA)$ in the proof of Proposition~\ref{P:few}, replacing $\chi$ by $P_0\chi$ changes $\nm{W^{1/2}\chi}$ by $\lle n^{3/8-1/2}$. After normalisation the expectation of the one-electron part does not increase. We may therefore restrict to the range of $P_0$, with an error $o(1)$. By invariance under rotations and spin the full subshells with $l<b$ contribute to $W$ a constant and bounded multiples of $N_A$ and $N_B$, which do not depend on $Z$. We include the difference of these multiples in $\hat\lambda$.

To summarise, for bounded $\hat\lambda$ there are integers $Z$ for which, up to $o(1)$ and an affine function of $i$, the energies for $|\cC|+m$ electrons in units of $\J$ are equal to the minima of $\hat\lambda N_B+W$ on $a_0+i$ electrons in $A\oplus B$.

\subsection{The electrons in $A$ as points on the sphere}
We now study the minima of $\hat\lambda N_B+W$ as $n\to\infty$. Since the angular momentum $L$ of $A$ tends to infinity, an electron in $A$ can be localised near a great circle, and we describe it by the axis of this circle, which is a point on the sphere. Let $d\omega$ be the normalised surface measure on the unit sphere $S^2$, $\mathcal H_l$ the space of spherical harmonics of degree $l$, and $\Pi_l$ the projection onto it. Let $Y_{km}$, $|m|\leq k$, be a real orthonormal basis of $\mathcal H_k$ in $L^2(d\omega)$. For $\omega\in S^2$ let $\varphi_\omega\in\mathcal H_l$ be a unit vector of highest weight with respect to the axis $\omega$. Then
\[
 |\ip{\varphi_\omega,\varphi_{\omega'}}|=\Bigl(\frac{1+\omega\cdot\omega'}2\Bigr)^l,\qquad (2l+1)\int|\varphi_\omega\rangle\langle\varphi_\omega|\,d\omega=1.
\]
The first formula holds because $\varphi_\omega(x)$ is a multiple of $((e_1+\sqrt{-1}\,e_2)\cdot x)^l$, where $(e_1,e_2,\omega)$ is an oriented orthonormal basis, and the second follows from invariance under rotations.

Let $\nu_A=\nu_{z_A}$ and $\nu_B=\nu_0$, and let $J^k_{AA}$, $J^k_{AB}$ and $J^k_{BB}$ be the integrals of $r_<^k/r_>^{k+1}$ with respect to $\nu_A\otimes\nu_A$, $\nu_A\otimes\nu_B$ and $\nu_B\otimes\nu_B$. The $2\times2$ matrix of these numbers is positive semidefinite, since the kernel is $(rr')^{-1/2}\exp(-(k+1/2)|\log(r/r')|)$.

The angular part of the repulsion in $A$ is measured by the following quantity. For $a$ points $\omega_1,\dots,\omega_a$ let $\zeta=\sum_{i=1}^a\delta_{\omega_i}-a\,d\omega$ and, with sums over the positive even $k$ and over $|m|\leq k$,
\[
 \nm\zeta_w^2=\sum_{k,m}w_k|\zeta(Y_{km})|^2,\qquad
 w_k=\frac{P_k(0)^2J^k_{AA}}{2k+1},\qquad
 \mathscr D(a)=\min_{\omega_i}\tfrac12\nm\zeta_w^2 .
\]
This seminorm has a continuous kernel, since $\sum(2k+1)w_k<\infty$ by Section~\ref{sec:const}. For the electrons in $B$ the corresponding quantity is a variance. On $t$ electrons in $B$, with spin, let
\[
 T_{km}=\dG(\Pi_bY_{km}\Pi_b),\qquad
 \mathscr V(\psi)=\tfrac12\sum_{k,m}\frac{J^k_{BB}}{2k+1}\Var_\psi T_{km},
\]
with the same range of summation, where $\Var_\psi T=\nm{(T-\ip T_\psi)\psi}^2$ for unit vectors $\psi$ and arbitrary $T$.

\begin{lemma}\label{L:cl}
For fixed $a_1$ electrons in $A\oplus B$ the expectation of $W$ is bounded below by the average over $t=N_B$ of
\begin{align*}
 c_1a_1+c_2t&+\tfrac12J^0_{AA}a^2+J^0_{AB}at+\tfrac12J^0_{BB}t^2\\
 &+\min_{\omega_i,\psi}\{\tfrac12\nm{\zeta+f_\psi\,d\omega}_w^2+\mathscr V(\psi)\}-o(1)
\end{align*}
as $n\to\infty$, where $a=a_1-t$ and the minimum is over $a$ points $\omega_i$ and unit vectors $\psi$ of $t$ electrons in $B$. The constants $c_1$ and $c_2$ do not depend on $a_1$, $t$ and $n$. They and the coefficients of the even mean-zero polynomials $f_\psi$ of degree $\leq2b$ are bounded in terms of $b$ and $z_A$. At $t=0$ and at $t=2b+1$, if $t\leq a_1$, there are states with these occupations for which the reverse bound holds with $\mathscr D(a)$ for the minimum and $+o(1)$ for the error.
\end{lemma}
\begin{proof}
\textit{A truncated kernel.} For $0<\varsigma<1$ consider the kernel
\[
 \sum_{k\geq0}\varsigma^{k+1/2}\frac{r_<^k}{r_>^{k+1}}P_k\Bigl(\frac{x\cdot y}{rr'}\Bigr)=\frac{\sqrt\varsigma}{\sqrt{r_>^2-2\varsigma x\cdot y+\varsigma^2r_<^2}}\qquad(r=|x|,\ r'=|y|).
\]
It is at most $|x-y|^{-1}$, since $r_>^2-2\varsigma x\cdot y+\varsigma^2r_<^2-\varsigma|x-y|^2=(1-\varsigma)(r_>^2-\varsigma r_<^2)$, and the angular mean of the difference is $(1-\sqrt\varsigma)/r_>$. For fixed $\varsigma$ the terms with $k>k_0$ have expectation $O_\varsigma(\varsigma^{k_0})$, uniformly in $n$. For fixed $k$ and large $n$ we have $\Pi_LY_{km}\Pi_b=0$ by the triangle rule, and in operator norm
\begin{equation}\label{coh}
 \Pi_LY_{km}\Pi_L=P_k(0)(2L+1)\int Y_{km}(\omega)|\varphi_\omega\rangle\langle\varphi_\omega|\,d\omega+o(1).
\end{equation}
To prove \eqref{coh}, note that $\mathcal H_k$ occurs once in $\mathcal H_L\otimes\mathcal H_L$, so the operator on the left is a multiple of the integral. To find the factor, we take expectations in $\varphi_{\omega'}$. As $|\varphi_{\omega'}|^2$ concentrates uniformly on the great circle perpendicular to $\omega'$, the left side gives $P_k(0)Y_{km}(\omega')+o(1)$ by the addition theorem. By the overlap formula the integral with the factor $2L+1$ gives $Y_{km}(\omega')+o(1)$, and it has bounded norm.

\textit{The lower bound.} It follows that for large $n$ the operator $W$ with the truncated kernel preserves $t$, and there is no exchange term between $A$ and $B$. For given $t$ we insert the resolution of the identity above for each of the $a$ electrons in $A$ and use \eqref{coh}. By the addition theorem and the convergence of the radial integrals the expectation is, up to $o(1)$, an average over $\omega_1,\dots,\omega_a$ of expectations in unit vectors $\psi$ of $t$ electrons in $B$. For each $k,m$, now including $k=0$, we get, with $q=P_k(0)\sum_i Y_{km}(\omega_i)$,
\[
 \frac{\varsigma^{k+1/2}}{2(2k+1)}
 (J^k_{AA}q^2+2J^k_{AB}qT_{km}+J^k_{BB}T_{km}^2)
\]
minus the terms in which both factors belong to the same electron. By the addition theorem and invariance under rotations the sum of the latter over $m$ is a number for each electron, and in the limit $k_0\to\infty$, $\varsigma\to1$ these numbers are $\frac12\sum_{k}J^k_{AA}P_k(0)^2$ in $A$ and $\frac12\sum_{i=0}^bJ^{2i}_{BB}c_{b,i}$ in $B$. This gives $c_1$ and $c_2$. The terms with odd $k$ vanish.

For even $k>0$ we write $\ip{T_{km}^2}_\psi=\ip{T_{km}}_\psi^2+\Var_\psi T_{km}$ and complete the square in $q$. The coefficient of $Y_{km}$ in $f_\psi$ is $J^k_{AB}\ip{T_{km}}_\psi/P_k(0)J^k_{AA}$, and the remaining multiple of $\ip{T_{km}}_\psi^2$ is nonnegative because the matrix is positive semidefinite. We let $k_0\to\infty$ and then $\varsigma\to1$. This proves the lower bound, since $\sum(2k+1)w_k<\infty$ and $T_{km}=0$ for $k>2b$.

\textit{The upper bound.} We fill $B$ with electrons of one spin or leave it empty, so that $T_{km}\psi=0$ for $k>0$. In $A$ we take a determinant of vectors $\varphi_\omega$ of one spin, with axes chosen independently in disjoint small caps about distinct points for which $\frac12\nm\zeta_w^2$ is close to $\mathscr D(a)$. The Gram matrix of these vectors tends uniformly to the identity. For fixed $k$ the matrix elements of $\Pi_LY_{km}\Pi_L$ have the limits given above on the diagonal and tend to zero off the diagonal, by \eqref{coh} and the overlap formula.

It remains to estimate the expectation of the difference of the kernels. The pair density of the determinant is at most a constant times the sum of the products $|\varphi|^2(x)|\varphi'|^2(y)$ over pairs of distinct orbitals $\varphi,\varphi'$, because the inverse Gram matrix is bounded, also on two-forms. For a cap $\Sigma$ the mean of $|\varphi_\omega\rangle\langle\varphi_\omega|$ over $\omega\in\Sigma$ is at most $\Pi_L/(2L+1)\omega(\Sigma)$, so the mean angular density is at most $1/\omega(\Sigma)$. Since the axes are independent, the mean of the error is at most a constant depending on the caps times $1-\sqrt\varsigma$. We let $n\to\infty$, then $\varsigma\to1$, and then shrink the caps.
\end{proof}

We also need to know that the discrete energy $\mathscr D(a)$ hardly depends on small changes of the configuration or of the number of points.

\begin{lemma}\label{L:disc}
Uniformly for the polynomials above, $\tfrac12\nm{\zeta+f_\psi\,d\omega}_w^2\geq\mathscr D(a)-o(1)$ as $a\to\infty$. For fixed integer $m>0$ and $\eta>0$ there are arbitrarily large $a_0$ with $|\mathscr D(a)-\mathscr D(a_0)|\leq\eta$ when $|a-a_0|\leq m$.
\end{lemma}
\begin{proof}
\textit{Growth of $\mathscr D$.} We first show that $\mathscr D(a)=o(a)$. We divide the sphere into finitely many small cells and choose in each cell independent uniformly distributed points, whose number differs from $a$ times the area of the cell by less than $1$, with $a$ points altogether. For a fixed partition the mean of $\zeta$ has bounded norm. The sum of the variances divided by $a$ is small if the cells are small, uniformly in $a$, since the kernel is continuous.

\textit{Transport of points.} For an even mean-zero polynomial $f$ let $\nabla^2v=f$ on $S^2$, and let $\phi_\tau$ be the flow of $\nabla v$. Then $a(\phi_{1/a})_*d\omega=(a-f+O(1/a))d\omega$. We claim that $\nm{(\phi_\tau)_*\zeta}_w\leq\exp(C|\tau|)\nm\zeta_w$ for measures $\zeta$ of total mass zero, uniformly for bounded degrees and coefficients of $f$.

To prove this, consider the operator $A_v=-\operatorname{div}(\cdot\,\nabla v)$, which has a bounded symmetric part in $L^2$. It changes degrees by bounded even numbers, and its norm on degree $k$ is $O(k)$. The numbers $J^k_{AA}$ are integrals of $(2k+1)/((k+1/2)^2+\xi^2)$ against a positive measure in $\xi$, by Fourier transformation in $\log r$, so $w_{k+2}/w_k=1+O(1/k)$. Hence, if $D_w$ is the operator that multiplies degree $k$ by $\sqrt{w_k}$ on the even functions of mean zero, then $D_wA_vD_w^{-1}-A_v$ is bounded, and $D_wA_vD_w^{-1}$ has a bounded symmetric part. This gives a differential inequality for the squared norm for smooth densities, and the general case follows by weak approximation, since the kernel is continuous.

\textit{The first assertion.} We apply $(\phi_{-1/a})_*$ with $f=f_\psi$ to $\zeta+f_\psi\,d\omega$ and get the measure $\zeta$ of the transported points plus $O(1/a)\,d\omega$. Hence $\sqrt{2\mathscr D(a)}-C/a\leq\exp(C/a)\nm{\zeta+f_\psi\,d\omega}_w$, which proves the first claim, since $\mathscr D(a)=o(a)$.

\textit{The second assertion.} Let $\zeta$ belong to $a$ minimising points, and let $f$ be the sum of the terms of even degree $0<k\leq k_0$ in the expansion of $\delta_\omega$. We transport the points by $\phi_{1/a}$ and add the point $\omega$. The measure $\zeta$ of the new points is $(\phi_{1/a})_*\zeta+\delta_\omega-(1+f)d\omega+O(1/a)d\omega$. In the mean over $\omega$ the product of the first term with $\delta_\omega-(1+f)d\omega$ vanishes, since it is a rotation-invariant linear functional of $\zeta$ and $\zeta$ has mass zero. Hence $\mathscr D(a+1)-\mathscr D(a)\leq\tfrac12\sum_{k>k_0}(2k+1)w_k+o(1)$, and the upper limit of the left side is at most zero. If the second claim were false, then $\mathscr D$ would decrease by at least $\eta/2$ on each interval $[a_0-m,a_0+m]$ with large $a_0$, which contradicts $\mathscr D\geq0$.
\end{proof}

\subsection{The fluctuations in $B$}
The last ingredient is a lower bound for $\mathscr V$. It shows that a subshell $B$ that is neither empty nor filled with $2b+1$ electrons has large fluctuations, and this is what rules out the intermediate occupations.

\begin{lemma}\label{L:var}
There is an absolute constant $c>0$ such that, if $b$ is large, $\bar b=2b+1$ and $0<t<\bar b$, every normalised state $\psi$ of $t$ electrons in $\mathcal H_b\otimes\mathbb C^2$ satisfies
\[
 \mathscr V(\psi)\geq c\,\frac t{\bar b}\Bigl(1-\frac t{\bar b}\Bigr)\log^2b .
\]
\end{lemma}
\begin{proof}
\textit{Reformulation.} For even $2\leq k\leq2b$ the squared Hilbert--Schmidt norm of $\Pi_bY_{km}\Pi_b$ is $\bar b c_{b,k/2}\geq cb/k$, by the integral of three spherical harmonics and Section~\ref{sec:const}. Moreover $J^k_{BB}\geq c\log(2+k)/k$. This holds because, in the notation of Section~\ref{sec:const} with $e=1$, $r_<\xi^k\geq c$ if $k^{-1/2}\leq\Theta\leq1$ and $0\leq\Theta'-\Theta\leq1/k\Theta$. Let $\hat Y_{km}$ be $\Pi_bY_{km}\Pi_b$ divided by its Hilbert--Schmidt norm. Then $\mathscr V=\sum_{k,m}\varkappa_k\Var_\psi\dG(\hat Y_{km})$ with $\varkappa_k\geq cb\log(2+k)/k^3$. Together with the normalised identity the $\hat Y_{km}$ form an orthonormal basis of the matrices on $\mathcal H_b$ that are symmetric in a real orthonormal basis, since they are orthogonal and their number is $\bar b(\bar b+1)/2$.

\textit{Pairs of nearby axes.} The next step is to pass from the operators $\hat Y_{km}$ to operators that are localised on the sphere. Let $\mathfrak e_{\omega\omega'}=|\varphi_\omega\rangle\langle\varphi_{\omega'}|$ in $\mathcal H_b$ and $\mathfrak e^+=\mathfrak e+\mathfrak e^{\mathsf T}$, where the transpose refers to a real basis. For dyadic $1\leq\ell\leq b^{1/4}$ let $S_\ell$ be the set of pairs $(\omega,\omega')$ at angle $\leq\pi/\ell$. We claim that
\begin{equation}\label{caps}
 \mathscr V\geq c\log b\sum_\ell\ell^3\iint_{S_\ell}\Var_\psi\dG(\mathfrak e^+_{\omega\omega'})\,d\omega\,d\omega'.
\end{equation}
The quadratic form $\iint_{S_\ell}|\tr(T\mathfrak e_{\omega\omega'})|^2d\omega\,d\omega'$ on symmetric matrices $T$ is invariant under rotations. As each degree occurs once, it is diagonal in the basis $\hat Y_{km}$, with coefficients $\alpha_{\ell k}$. Expanding $\mathfrak e^+$ in this basis, we see that the integral in \eqref{caps} is $4\sum_{k,m}\alpha_{\ell k}\Var_\psi\dG(\hat Y_{km})$, since the identity has zero variance. So we have to bound the coefficients $\alpha_{\ell k}$ from above.

The resolution of the identity gives $\alpha_{\ell k}\leq\bar b^{-2}$. For large $k$ there is a better bound. Let $L_1,L_2,L_3$ be the components of the angular momentum. The operator $\sum_{i=1}^3(\ad L_i)^2$ multiplies $\hat Y_{km}$ by $k(k+1)$. On the two highest weights for the axis $\omega$, $L_i$ is $b\omega_i$ plus terms of size $O(\sqrt b)$ between equal and adjacent weights, and in the commutator with $\mathfrak e_{\omega\omega'}$ the numbers $b\omega_i$ and $b\omega_i'$ are subtracted. So on $S_\ell$ the operator maps $\mathfrak e_{\omega\omega'}$ to a sum of boundedly many products $|\varphi\rangle\langle\varphi'|$ of unit weight vectors for the axes $\omega$ and $\omega'$, with weights $\geq b-2$ and coefficients $O((b/\ell+\sqrt b)^2)$. For each fixed weight the projections onto the weight vectors have the mean $\bar b^{-1}$ over $\omega$. We move the operator from $\hat Y_{km}$ to $\mathfrak e_{\omega\omega'}$ in the trace and get $k(k+1)\sqrt{\alpha_{\ell k}}\leq C(b/\ell+\sqrt b)^2/\bar b\leq Cb/\ell^2$. Hence
\[
 \sum_\ell\ell^3\alpha_{\ell k}\leq Cb^{-2}\sum_\ell\ell^3\min(1,(b/\ell k)^4)
 \leq C\min(b^{-5/4},b/k^3).
\]
Multiplied by $\log b$ this is at most $C\varkappa_k$, as one sees by considering $k\leq b^{3/4}$ and $k>b^{3/4}$ separately. This proves \eqref{caps}.

\textit{Occupation numbers.} Let $N_\omega=\dG(\mathfrak e_{\omega\omega})$ and $y=t/\bar b$. On $t$ electrons $\int N_\omega d\omega=y$, and $N_\omega$ has eigenvalues in $\{0,1,2\}$. Hence
\[
 \tfrac12\iint\nm{(N_\omega-N_{\omega'})\psi}^2d\omega\,d\omega'
 =\int\nm{(N_\omega-y)\psi}^2d\omega=:\varrho\geq y(1-y).
\]
In other words, the occupation number $N_\omega$ cannot be the same for all axes. We now compare $N_\omega$ and $N_{\omega'}$ along a chain of intermediate axes. By the triangle inequality the pairs with angle outside $[\eta,\pi-\eta]$ contribute at most $C\eta^2\varrho$, which is less than $\varrho/2$ for a suitable constant $\eta$. For every other pair we divide the arc from $\omega$ to $\omega'$ into $2\ell$ equal steps. By the overlap formula the vectors $\varphi$ at the $2\ell+1$ points and their complex conjugates, which belong to the opposite axes, have a Gram matrix $1+O(\exp(-c\sqrt b))$. Multiplication by its inverse square root makes them orthonormal, preserves the conjugate pairs and changes them by $O(\exp(-c\sqrt b))$. Such errors are negligible, since $y(1-y)\geq1/2\bar b$.

Let $\mathfrak e_{ij}$ be the operators $|\varphi_i\rangle\langle\varphi_j|$ for the new vectors, $0\leq i,j\leq2\ell$, and let $N_i=\dG(\mathfrak e_{ii})$. The $N_i$ commute and have joint eigenvalues in $\{0,1,2\}$, so that
\[
 (N_0-N_{2\ell})^2\leq2|N_0-N_{2\ell}|\leq2\sum_{j<\ell}(N_{2j}-N_{2j+2})^2 .
\]
For consecutive $i,j,k$ we have
\[
 2(\mathfrak e_{ii}-\mathfrak e_{kk})=\bigl[\mathfrak e^+_{ik}+[\mathfrak e^+_{ij},\mathfrak e^+_{jk}],\mathfrak e^+_{ki}\bigr],
\]
since the inner bracket is $\mathfrak e_{ik}-\mathfrak e_{ik}^{\mathsf T}$. Second quantisation preserves brackets, and the operators $\dG(\mathfrak e^+)$ have bounded norm. We may subtract from each of them its expectation in $\psi$. Expanding the brackets and applying the last factor of each product to $\psi$, we bound $\nm{(N_i-N_k)\psi}^2$ by $C$ times the sum of the variances of the four operators.

The corresponding pairs of axes lie in $S_\ell$ and have angle $\theta/\ell$ or $\theta/2\ell$, where $\theta$ is the angle between $\omega$ and $\omega'$. By invariance under rotations the distribution of each pair has density at most $C\ell^2$ with respect to $d\omega\,d\omega'$. Integrating the $O(\ell)$ terms, we get
\[
 y(1-y)\leq C\ell^3\iint_{S_\ell}\Var_\psi\dG(\mathfrak e^+_{\omega\omega'})\,d\omega\,d\omega' .
\]
Summation over the dyadic $\ell\leq b^{1/4}$ proves the lemma by \eqref{caps}.
\end{proof}

\subsection{Conclusion}
We can now put the pieces together.

\begin{proof}[Proof of Theorem~\ref{T5}]
Let $\bar b=2b+1$ and $e=\sqrt{1-z_A^2}$, and let $p_e(r)$ be the probability that $1+e\cos\Theta>r$, as in Section~\ref{sec:const}. Since $J^0_{AA}$, $J^0_{AB}$ and $J^0_{BB}$ are the means of $r_<$, they are the inner products of $p_e$ and $p_1$ in $L^2(0,2)$. Thus by Lemma~\ref{L:FV},
\[
 J':=J^0_{AA}-2J^0_{AB}+J^0_{BB}=\nm{p_e-p_1}_2^2,\qquad
 J'':=J^0_{AA}-J^0_{AB}=2(1-e)/\pi^2+J'/2 .
\]
In the mean, $J''$ is the amount by which an electron in $A$ is repelled less by an electron in $B$ than by another electron in $A$. By the formula $p_e(r)=\pi^{-1}\arccos((r-1)/e)$ the difference $p_e-p_1$ is $O(\sqrt{1-e})$ within $2(1-e)$ of the endpoints of $[0,2]$, and $O((1-e)/\sqrt \varrho)$ at larger distance $\varrho$ from them. Thus $J'\leq C_S b^{-2}\log b$ by \eqref{zA}.

\textit{The choice of the parameters.} We use Section~\ref{sec:red} with $\hat\lambda+c_2=a_0J''-\bar bJ'/2$, where $a_0$ is chosen below. For $a_1=a_0+i$ the polynomial terms in Lemma~\ref{L:cl} plus $\hat\lambda t$ are, up to an affine function of $i$,
$\tfrac12J^0_{AA}i^2-J''it+\tfrac12J't(t-\bar b)$.
We first check that for $i=0$ the last term plus $\mathscr V$ is nonnegative, so that a partial occupation of $B$ brings no gain. This is clear if $t=0$ or $t\geq\bar b$. For $0<t<\bar b$ and $y=t/\bar b$ the last term is at least $-C_S y(1-y)\log b$, and Lemma~\ref{L:var} suffices if $b$ is large. We choose $b$ large enough for this and for $2s_0^{3/4}/3>S$.

Let $\eta=1/8$. By Lemma~\ref{L:disc} with $m=2\bar b+1$ we can choose $a_0\geq4b+4$ such that $|\mathscr D(a)-\mathscr D(a_0)|\leq\eta$ for $|a-a_0|\leq m$, and such that the $o(1)$ in the first assertion of that lemma is at most $\eta$ for these $a$.

\textit{The three energies.} For $i=0$ we have $t\leq2\bar b$, so after subtraction of the affine function the energy is at least $\mathscr D(a_0)-2\eta-o(1)$. For $i=-1$ and $i=1$ we use the upper bounds in Lemma~\ref{L:cl} with $t=0$ and $t=\bar b$, respectively. Thus $B$ is empty when an electron is removed, and contains $\bar b$ electrons of one spin when an electron is added. The sum of these two energies is at most $J^0_{AA}-\bar bJ''+2\mathscr D(a_0)+2\eta+o(1)$. Consequently
\[
 D(N,Z)/\J\leq J^0_{AA}-\bar bJ''+6\eta+o(1)
 \leq1-4(3S+6)/\pi^2+6\eta+o(1)<-S .
\]
Here $N=|\cC|+2b^2+a_0$ and $N/Z^{3/4}\to2s_0^{3/4}/3>S$ as $n\to\infty$. Since $n$ can be arbitrarily large, this gives infinitely many pairs and proves the theorem.
\end{proof}

\addcontentsline{toc}{section}{References}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}